\documentclass[12pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=5.90in,textheight=8.72in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\definecolor{ink}{RGB}{22,58,85}
\definecolor{accent}{RGB}{147,60,27}
\usepackage[colorlinks=true,allcolors=ink,pdfauthor={},pdftitle={Optimal reliability at excess four. A classification and a length law}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\om}{\omega}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\grad}{\nabla}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv~#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\begin{document}

\begin{center}
{\LARGE\bfseries Optimal reliability at excess four\\[5pt]
\Large A classification and a length law\par}
\end{center}
\begin{abstract}
For graphs with four more edges than vertices we determine exactly when a single graph maximizes all-terminal reliability for every edge survival probability. In each residue class of the edge count modulo twelve there is an explicit cutoff. The largest order is $144$. At every affirmative size the winner is unique for every interior probability and simultaneously maximizes each successful deletion count. The classification holds for simple graphs and for multigraphs.

At each interior probability all optimal graphs are weak subdivisions of the Wagner graph. For at least twelve edges all lengths are positive. A scalar optimization predicts every length to bounded additive error, uniformly in the probability. We prove separate balance of the eight cycle lengths and four chord lengths for at least $6144$ edges. The ratio of their means, chords to cycle edges, tends to $\sqrt{10}-2$ when both $m$ and $m(1-p)/p$ tend to infinity. We locate the first loss of overall balance on the failure scale $m^{-3/2}$ and show that the number of distinct optimal designs grows linearly with $m$.

For general positive excess we give a necessary and sufficient continuous criterion for uniform optima at infinitely many sizes. The proof at excess four combines an integer estimate for small cuts, supporting planes for matroid polynomials and a quadratic comparison of integer roundings. Exact finite certificates are included.
\end{abstract}

\section{The reliability question}\label{sec:intro}

When each edge of a connected network has a small chance of failing, a good design has few small cuts. If, instead, each edge has a small chance of surviving, many spanning trees are desirable. Can a single graph optimize both criteria and remain optimal between the two extremes? We give a complete answer when the number of edges exceeds the number of vertices by four. The answer changes several times with the order of the graph. The last affirmative case has 144 vertices. Even after the last such graph, a single eight-vertex graph governs every optimal design.

Each edge survives independently with probability $p$. Write $R_G(p)$ for the probability that all vertices of $G$ remain connected. A graph is \emph{$p$-optimal} if it maximizes $R_G(p)$ among graphs with the same numbers $n,m$ of vertices and edges, and \emph{uniformly optimal} if it does so for every $p\in[0,1]$. We consider simple graphs and multigraphs separately, allowing loops in the latter class. Uniqueness means up to isomorphism. The excess $m-n$ is four throughout our classification. Thus a connected graph has corank $m-n+1=5$. We take $n\ge1$ for multigraphs and $n\ge5$ for simple graphs. These are exactly the ranges in which the respective classes are nonempty.

The Wagner graph $W$ consists of a cycle on $0,\ldots,7$ and the four chords joining opposite vertices. We call the cycle edges \emph{rails} and the chords \emph{rungs}. A length is the number of edges in a replacement path. Lengths are \emph{balanced} when their maximum and minimum differ by at most one. A weak subdivision allows some lengths to be zero, meaning contractions along a forest. Write
\[
 m=12q+s,\quad 0\le s\le11,\qquad u=m/12.
\]

\begin{theorem}[All orders]\label{t:last}
For $m<12$ a uniformly optimal graph exists in every nonempty class. For $m\ge12$ one exists precisely when $1\le q<Q_s$, where
\begin{equation}\label{eq:Qs}
\begin{array}{c|rrrrrrrrrrrr}
 s&0&1&2&3&4&5&6&7&8&9&10&11\\\hline
 Q_s&7&6&7&7&13&7&7&6&1&6&5&4
\end{array}
\end{equation}
Whenever it exists, it is the unique maximizer at every interior probability. This holds in both classes. The last order is $n=144$, with eight rails of length $12$ and four rungs of length $13$.
\end{theorem}

The cutoff is a consequence of twelve separate obstructions. Each row in Figure~\ref{fig:atlas} starts at $q=1$ and terminates at its own threshold. In particular all sizes $m=12q+8$ with $q\ge1$ fail. At the other extreme, the six sizes $88,100,112,124,136,148$ are isolated affirmative cases. The distinction between the number $m$ of edges and the number $n=m-4$ of vertices matters in using the table.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.64cm,y=-.48cm]
\foreach \q in {1,...,13}{\node[font=\footnotesize] at (\q,0) {\q};}
\node at (7,-.85) {$q$};
\foreach \s/\k in {0/7,1/6,2/7,3/7,4/13,5/7,6/7,7/6,8/1,9/6,10/5,11/4}{
\node[font=\footnotesize] at (0,\s+1) {\s};
\foreach \q in {1,...,13}{
\ifnum\q<\k\relax
\fill[ink] (\q,\s+1) circle (3pt);
\else
\draw[accent,line width=.65pt] (\q-.095,\s+.88)--(\q+.095,\s+1.12)
(\q-.095,\s+1.12)--(\q+.095,\s+.88);
\fi
}}
\node at (-.9,6.5) {$s$};
\draw[ink!40] (.45,.5)--(.45,12.5) (.45,.5)--(13.5,.5);
\end{tikzpicture}
\caption{Existence at $m=12q+s$. A solid disc marks a uniform optimum. Crosses continue indefinitely to the right.}\label{fig:atlas}
\end{figure}

For example, $m=73$ fails although both 72 and 74 succeed. At 73 edges an optimum for very high survival must give just one of twelve paths an extra edge beyond length six. The placement that wins this contest has fewer spanning trees than a different, uneven subdivision. At 74 edges two longer rungs can be placed opposite one another, and this time every deletion count is optimized. The proof produces the competing graphs as well as certifying when none can do better.

\begin{theorem}[Structure at a fixed probability]\label{t:struct}
For $0<p<1$ every $p$-optimal graph is a weak subdivision of $W$, and for $m\ge12$ all lengths are positive. For each fixed $m$ there is a unique optimum for all $p<1$ sufficiently close to $1$. When $m\ge12$ it has lengths given by Table~\ref{tab:masks}. For $m\ge6144$ every maximizer at every $0<p<1$ has balanced rails and balanced rungs separately.
\end{theorem}

The quantitative threshold $6144$ makes the assertion of separate balance effective. It is a sufficient bound obtained from derivative estimates. The status of separate balance in the remaining finite range is discussed in Section~\ref{sec:algorithm}. The other two structural assertions have no size exceptions.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.94]
\foreach \i in {0,...,7}{
\coordinate (v\i) at ({112.5-45*\i}:1.65);
\node[font=\small] at ({112.5-45*\i}:2.00) {\i};
}
\foreach \i in {0,...,3}{
\pgfmathtruncatemacro{\j}{\i+4}
\draw[accent,line width=1.05pt,dashed] (v\i)--(v\j);
}
\draw[ink,line width=1.35pt] (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--(v6)--(v7)--cycle;
\foreach \i in {0,...,7}{\fill[ink] (v\i) circle(2.35pt);}
\draw[ink,line width=1.35pt] (2.7,.48)--(3.65,.48);
\draw[accent,line width=1.05pt,dashed] (2.7,-.42)--(3.65,-.42);
\node[anchor=west] at (3.85,.48) {8 rails of length 12};
\node[anchor=west] at (3.85,-.42) {4 rungs of length 13};
\end{tikzpicture}
\caption{The kernel at $m=148$. The crossing at the center is not a vertex. The replacement paths add $8\cdot11+4\cdot12=136$ vertices.}
\label{fig:w}
\end{figure}

The means of the two groups need not stay close. Set
\[
 \lambda=u(1-p)/p,\qquad \alpha=3/\sqrt{10}.
\]
For $a\in[\alpha,1]$ let $f_j(a)$ count deletable $j$-sets of $W$ with weights $a$ on rails and $3-2a$ on rungs, multiplying the weights in each set. A deletable set is one whose removal preserves connectivity. Explicit formulas appear in \eqref{eq:fj}.

\begin{theorem}[Length law]\label{t:law}
For $\lambda>0$, the polynomial
\[
 f_2(a)+\lambda f_3(a)+\lambda^2 f_4(a)+\lambda^3 f_5(a)
\]
has a unique maximizer $a(\lambda)$ in $[\alpha,1]$. As $\lambda$ increases, $a(\lambda)$ decreases strictly from $1$ to $\alpha$. In every optimal graph with $m\ge12$ each rail length is $u a(\lambda)+O(1)$ and each rung length is $u(3-2a(\lambda))+O(1)$, with absolute error bounds independent of $m,p$. In particular the ratio of mean rung length to mean rail length tends to $\sqrt{10}-2$ if $m\to\infty$ and $\lambda\to\infty$.
\end{theorem}

The joint limit includes fixed survival probability, vanishing survival probability and even survival tending to one if it does so slowly enough. Two different scales arise near perfect survival. Failure probability of order $m^{-1}$ changes the limiting proportions. Failure probability of order $m^{-3/2}$ already changes which integer lengths occur. Section~\ref{sec:transition} gives the thresholds for the first failure of overall balance.

\begin{theorem}[Number of optimal designs]\label{t:switch}
For $m\ge6144$ and fixed $p\in(0,1)$ one can find every optimum by testing at most $20580$ length vectors, given the scalar optimum to the precision specified in Section~\ref{sec:algorithm}. As $p$ ranges over $(0,1)$ the number of distinct optimal isomorphism types is of order $m$. The number of distinct reliability polynomials attaining the maximum on an open interval, and the number of changes between them, are also of order $m$.
\end{theorem}

The numerical bound $20580$ refers to the exact scalar rule. A variant in Section~\ref{sec:algorithm} uses comparisons with rational test values of $a$ and requires no rounding of a real root.

\subsection{Earlier work and scope}

Boesch \cite{Boesch} framed the extremal problem in terms of unreliability polynomials. Uniform maximizers can fail to exist \cite{Myrvold}. Romero \cite{Survey} surveys the different notions of optimality. Ath and Sobel \cite{Ath} proposed families of uniformly optimal networks, including a sequence of Wagner subdivisions. Romero and Safe \cite{RS} disproved this prediction at corank five. Landgren and Steif \cite[Sections 5--10]{LS} treated multigraphs, corrected the classification for excess three, and identified further failures at excess four. In their Proposition 10.4 the limiting ratio $\sqrt{10}-2$ arises from optimizing spanning trees with a common real length on each edge orbit. Romero \cite[Propositions 24 and 32, Theorem 33]{Romero} obtained uniqueness near perfect survival for simple graphs in the relevant range and excluded uniform optima for $n\ge167$. His parameter is the probability of failure. See also the journal treatment \cite{Reduced}.

In the language of \cite[Conjecture 1]{LS}, Theorem~\ref{t:last} gives a classification in (e), Theorem~\ref{t:struct} gives (a) and (b) at all sizes and (c) for $m\ge6144$, and Theorem~\ref{t:law} gives a joint-limit formulation of (d). Part (b) here concerns an interval depending on $m$. The Petersen graph questions at excess five are separate.

For the endpoint we use the idea of supporting inequalities for subdivision counts, also used in the Petersen work recorded at Left to Solve \cite{LTS}. We apply matroid log-concavity twice, to individual deletion counts and to a sum of them. The latter application permits a uniform comparison of all integer optima with a single continuous optimum. A separate estimate for integer rounding is necessary to prove the last assertion of Theorem~\ref{t:struct}.

\subsection{Which extremal order is being tested?}

Three comparisons of connected graphs of the same size and order
will help distinguish the conclusions. Consider simple graphs for the
moment. For an edge set $A$ let $k(A)$ count components, including
isolated vertices, in the spanning subgraph with edges $A$. Put
\[
 N_i^{(b)}(G)=\#\{A\subseteq E(G)\mid |A|=i,\ k(A)\le b\}.
\]
One can ask to maximize these numbers simultaneously for every $i,b$,
to maximize just the row $b=1$, or to maximize the average of the
conditional success probabilities $N_i^{(1)}(G)/\binom mi$ against
every binomial law with parameters $m,p$. The last comparison is
uniform optimality. The middle comparison is coefficientwise in the
basis $p^i(1-p)^{m-i}$. It says that the graph remains optimal under
\emph{any} law on surviving edge sets invariant under permutations of
all $m$ edges. Indeed, conditional on the size, such a set is uniform.
Conversely one can concentrate the law of the size at a single $i$.
Thus the coefficient assertion in the abstract also covers dependent
failures under this symmetry assumption.

The first comparison defines a strong graph. Romero
\cite[Theorem 10]{Strong} characterizes these graphs by the Whitney
polynomial. To see how the comparison interacts with Tutte
maximality, use the convention
\[
 U_G(X,Y)=\sum_{A\subseteq E(G)}X^{k(A)-1}Y^{|A|-n+k(A)},
 \qquad T_G(x,y)=U_G(x-1,y-1).
\]
A Tutte maximum in the sense of Kahl and Luttrell \cite{KL} satisfies
$T_G-T_H=(x+y-xy)P_H$ for each competitor $H$, with $P_H$ a
polynomial having nonnegative coefficients. Substitution gives
\[
 U_G-U_H=(1-XY)P_H(1+X,1+Y).
\]
On each diagonal with fixed $Y$-exponent minus $X$-exponent, the
coefficients on the left are differences of counts at a fixed edge
number. Their partial sums in order of increasing $X$-exponent
telescope to coefficients of $P_H(1+X,1+Y)$. This proves strong
optimality, and explains why the change of variables matters to a
converse. The row $b=1$ by itself retains only $U_G(0,Y)$.
Equivalently, in the multivariate Tutte framework \cite{Sokal},
this row can be extracted by taking the coefficient of $v$ in
$\sum_A v^{k(A)}t^{|A|}$.

For excesses zero, one and two, the classical uniform optima of
Boesch, Li and Suffel \cite{BLS} also maximize the Tutte polynomial
in this order \cite[Theorems 3.2, 4.3 and 5.6]{KL}. At excess four
there is already a distinction on seven vertices. Kahl and Luttrell
\cite[Figure 1]{KL} discuss this class using acyclic orientations.
Here is a small witness using just three surviving edges. Let $G$
be $W$ with rail $01$ contracted and $H$ be $K_{3,4}$ with one
edge removed. The first graph is our unique uniform optimum by
Section~\ref{sec:small}. The contracted rail belonged to exactly one
four-cycle, $0154$, and $W$ has no triangles. Consequently $G$ has
one triangle, whereas $H$ has none. Three edges of a simple graph
on seven vertices leave four components unless they form a triangle.
Thus
\[
 N_3^{(4)}(G)=164<165=N_3^{(4)}(H).
\]
For comparison, the connected row in decreasing order of size is
\[
\begin{array}{c|rrrrrr}
 i&11&10&9&8&7&6\\ \hline
 G&1&11&55&159&273&231\\
 H&1&11&54&152&255&216
\end{array}
\]
and vanishes below size six. These rows can be obtained by starting
each subset with seven singleton classes, merging the two classes of
each selected edge, and counting the subsets ending with one class.
The first row therefore beats the second even conditional on any
fixed size from six through nine. Yet this graph class has no strong
graph, since any such graph would have to be $G$.

\subsection{The two ends of the probability interval}

Near perfect survival, the size of the smallest cut and the number of
such cuts are the first two design criteria. Further ties call for
care with overlapping cuts. Brand, Cohen, Haber and Barzel
\cite[Definition 2.8 and Theorem 2.9]{BCHB} use a cubic graph
with a marked subset of edges to describe the high-survival problem
for fixed redundancy $r$ and sufficiently large order. In their
notation $r=m-(n-1)$, their probability is our $1-p$, and their
chain parameters obey
\[
 n=2(r-1)+(c-1)3(r-1)+\ell,\qquad 0\le\ell<3(r-1),
\]
where we use $\ell$ for the number of marked edges. At $r=5$ this
is $m=12c+\ell$. The marks record which chains have length $c+1$
instead of $c$. That description helps separate two questions.
For fixed $s$ one can compare marks by the leading unequal coefficient
of a polynomial in $q$ once $q$ is large. To obtain the last size of
uniform optimality one also needs the signs at small integer $q$ and
a comparison against competitors outside the marked family.

At low survival the relevant statistic is the spanning-tree count.
Jakobson and Rivin \cite[Proposition 1 and the discussion after
Remark 4]{JR} relate stationarity of the weighted tree sum at fixed
total weight to equal effective resistances. They single out exactly
the contrast between the eight-vertex M\"obius ladder and the cube.
The former has more spanning trees but fails to be
\emph{equiarboreal}, meaning that the tree inclusion counts depend on
the edge. In applying this observation to lengths one must reverse
which edges carry the weights. If $x_e$ is a positive integer length,
the number of spanning trees after subdivision of a connected kernel
$K$ is
\[
 B(x)=\sum_{T\ \mathrm{tree\ of}\ K}\prod_{e\notin T} x_e
     =\left(\prod_e x_e\right)\sum_T\prod_{e\in T} x_e^{-1}.
\]
In fact the chains left intact form $T$, and each other chain must
lose exactly one edge. A second missing edge would strand a piece of
that chain.

The first expression is a cographic basis polynomial, in the
half-plane class studied in \cite{COSW}. Its first and second
derivatives at the all-ones vector count trees avoiding a specified
edge or pair. In the language of transfer impedances \cite{BP} and
Rayleigh matroids \cite{CW}, avoidance of two distinct edges is
negatively correlated in a uniform spanning tree. For clarity, take
the reduced incidence columns $b_e$ in an arbitrary orientation,
and $L=\sum_e b_e b_e^{\mathsf T}$. With $\tau=\det L$, let
$\tau_e,\tau_{ef}$ count trees avoiding $e$ and avoiding both $e,f$,
respectively. The matrix-tree theorem and the determinant formula
for a rank-two update give
\[
 \frac{\tau_{ef}}{\tau}
 =\frac{\tau_e\tau_f}{\tau^2}
  -(b_e^{\mathsf T}L^{-1}b_f)^2 .
\]
Indeed, deleting the two edges subtracts $DD^{\mathsf T}$ from $L$
for $D=(b_e,b_f)$, and the two diagonal entries of
$I-D^{\mathsf T}L^{-1}D$ are the single-edge avoidance probabilities.

This gives an integer test. If $K$ has corank $r\ge2$ and one unit
of length is moved from $e$ to $f$ starting from common length
$q\ge2$, multiaffinity gives the exact gain
\[
 q^{r-2}\big(q(\tau_f-\tau_e)-\tau_{ef}\big).
\]
When $\tau_f>\tau_e$, the marginal counts alone guarantee a gain
for $q>\tau_e\tau_f/(\tau(\tau_f-\tau_e))$. In $W$, take a rail
and an incident rung in this order. The values
$(\tau,\tau_e,\tau_f,\tau_{ef})=(392,161,168,51)$ are equivalent
to \cite[Lemma 10.3]{LS}. The marginal bound guarantees a gain from
$q=10$ on, while the exact test starts at $q=8$, as in
\cite[Theorem 10.2]{LS}. Even that test misses the failure at $q=7$
in Theorem~\ref{t:last}.

\subsection{A crossing and the upper envelope}

The matroid interpretation of the whole reliability polynomial goes
through independent sets \cite{DW}. Its zeros as a function of the
failure probability are studied, for instance, by Royle and Sokal
\cite{Royle} and Brown and Mol \cite{BM}. Our changes of optimum
involve positive real zeros of \emph{differences} after a change to
failure odds. Brown, Ko\c{c} and Kooij \cite{BKK} give examples of
multiple crossings between graphs of the same order and size. Here
we can follow the previous transfer through the whole interval and
see why even knowing all crossings of one pair is insufficient.

For deletions of size $j$ from $W$, count only those leaving it
connected. The following table refines the tree calculation. Its
columns count the sets containing the indicated edges. To reproduce
it, loop over the $\binom{12}{j}$ subsets of the edge list in
Table~\ref{tab:graphs}, apply the component test above to the
complement, and increment the relevant columns for each success.
\[
\begin{array}{c|rrr}
 j & e=01 & f=04 & \text{both}\\ \hline
 2&11&11&1\\
 3&53&53&9\\
 4&136&137&33\\
 5&161&168&51
\end{array}
\]
At each degree the same multiaffine difference applies, with $r$
replaced by $j$ and tree avoidance counts replaced by the displayed
entries. Write $z=(1-p)/p$ and $h=qz$. The reliability of the
modified graph minus that of the initial graph, divided by $p^m z^2$,
is therefore
\[
 -1-9h+(q-33)h^2+(7q-51)h^3 .
\]
It is strictly negative for $2\le q\le7$. For $q\ge8$ there is
exactly one positive root by the rule of signs and the opposite signs
at zero and infinity. At $q=8$ this root lies between $5$ and $6$.
As $q$ grows, substituting $h=v/\sqrt q$ gives the limit $v^2-1$
for every fixed $v$. Testing on either side of $v=1$ shows that the
crossing satisfies $1-p\sim q^{-3/2}$. This elementary witness
already detects the correct scale. To decide which graph first
takes over at that scale one must compare moves of different sizes
and placements. Section~\ref{sec:transition} returns to that question.

\section{From graphs to twelve lengths}\label{sec:reduction}

For a connected graph let $C_j$ count $j$-edge sets whose deletion preserves connectivity. No more than five edges can be deleted. With $z=(1-p)/p$,
\begin{equation}\label{eq:rel}
 R_G(p)=p^m\sum_{j=0}^5 C_j z^j,\qquad C_5=\#\{\text{spanning trees of }G\}.
\end{equation}
Disconnected graphs lose for $0<p<1$. In the multigraph class one can strictly improve a graph with a bridge. Contract that bridge and subdivide an edge on a cycle in the contracted graph. Such an edge exists by the corank. If $A,B$ are the conditional connectivity probabilities of the contracted graph with this edge present and absent, the original probability is $p^2A+p(1-p)B$. The new one is $p^2 A+2p(1-p)B$, since either half alone attaches the new vertex. We have $B>0$, and the argument includes a loop. We work in the larger class until we exhibit simple maximizers.

\begin{lemma}[Kernel reduction, Landgren--Steif]\label{l:kernel}
Every bridgeless connected competitor has the same $C_j$ as a weak subdivision of one of the four graphs in Table~\ref{tab:graphs}. If this representative has all lengths positive, the competitor is isomorphic to it.
\end{lemma}
\begin{proof}
Use \cite[Proposition 5.1 and Theorem 5.2(b)]{LS}. The equivalence there preserves the numbers of disconnecting edge sets of every size, hence also their complements in the sets of all choices. The relevant cubic graphs are the four members of $\mathcal D_4$ in their Figure 10. Table~\ref{tab:graphs} identifies them by distinct spanning-tree counts, with direct checks of cubic degree and connectivity after any two deletions. For positive lengths, Case 1 of the proof of \cite[Theorem 5.2(c)]{LS} shows that all allowed edge shifts are trivial, giving the isomorphism assertion.
\end{proof}

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}clrrr@{}}
\toprule
$H$ & Edge list & $F_3(\one)$ & $F_4(\one)$ & $F_5(\one)$\\
\midrule
$H_0$&\texttt{01 02 03 12 14 25 34 36 47 56 57 67}&210&389&336\\
$H_1$&\texttt{01 02 03 12 14 25 36 37 46 47 56 57}&211&399&363\\
$Q$&\texttt{01 02 03 14 15 24 26 35 36 47 57 67}&212&408&384\\
$W$&\texttt{01 12 23 34 45 56 67 70 04 15 26 37}&212&409&392\\
\bottomrule
\end{tabular}
\caption{Edges indexed from 0 to 11. Here $Q$ is the cube. The counts use unit lengths.}\label{tab:graphs}
\end{table}

Write $x_i$ for the lengths, so $\sum_i x_i=m$. In a weak subdivision zero lengths mean contractions. For a graph $H$ in the table let
\[
 \mathcal D_{H,j}=\{S\subseteq E(H):|S|=j,\ H-S\text{ connected}\},\qquad
 F_{H,j}(x)=\sum_{S\in\mathcal D_{H,j}}\prod_{i\in S}x_i .
\]
Suppress $H$ when understood. Then $C_j=F_j(x)$. Two deletions in one path strand an internal piece. With at most one per path, the remaining pieces attach to their endpoints. Connectivity therefore reduces to the test on $H$, with the zero edges always available. We may bound $F_j$ on the entire nonnegative simplex, including vectors that need not describe a valid weak subdivision. In particular,
\begin{equation}\label{eq:second}
 F_0=1,\quad F_1=m,\quad F_2=(m^2-\norm{x}^2)/2.
\end{equation}
Here and below $\norm{\cdot}$ is Euclidean. The last formula follows from 3-edge-connectivity. Among integer lengths $F_2$ is maximized exactly at balance, by transferring one unit from a longer to a shorter path whenever they differ by at least two.

\subsection{A direct reduction and its equality cases}

We give a second proof of the reduction. It keeps track of the original graph when the optimum has fewer than twelve edges. It also explains why excluding zero lengths is enough to recover the graph itself, even though the reductions preserve only numerical data at intermediate stages.

For a connected graph $H$ with a length variable $x_e$ for each edge, put
\[
 D_H(t,x)=\sum_{S\subseteq E(H),\, H-S\ {\rm connected}}
 t^{|S|}\prod_{e\in S}x_e .
\]
The polynomial has degree at most $|E(H)|-|V(H)|+1$ in $t$. At unit lengths it is the enumerator in \eqref{eq:rel}. We use three operations on this polynomial.

\paragraph{Suppressing vertices.}
A bridgeless connected graph of positive excess has minimum degree at least two and has some vertex of degree at least three. Its edges decompose into chains with ends of degree at least three and internal vertices of degree two. To see this, start at a high-degree end and proceed through vertices of degree two. A separate component of degree-two vertices would be a cycle, impossible by connectivity. A chain can return to its starting vertex. It then becomes a loop upon suppression, of weight equal to the number of edges in the chain.

Two deletions in a chain separate at least one internal vertex from the rest. One deletion leaves each remaining part attached to an end, even for a returning chain. Thus the polynomial of the original graph at unit lengths equals $D_H$ of the suppressed graph with the stated positive integer weights. The suppressed graph remains bridgeless. Its excess is unchanged, and its minimum degree is at least three, counting a loop twice.

\paragraph{Combining a pair of edges.}
Suppose that $H$ is bridgeless and that deleting $e,f$ disconnects it. Both are nonloops, and the deletion leaves two components, joined in $H$ by exactly these two edges. For any $A$ avoiding $e,f$,
\[
 H-A-e\text{ is connected}\quad\Longleftrightarrow\quad
 H-A-f\text{ is connected}.
\]
Indeed, on either side of the original cut the surviving internal edges must connect that entire side, since only one crossing remains. This condition suffices in both cases. No deletable set contains both edges. Consequently, combining the two terms in which exactly one appears and then contracting $f$ gives
\begin{equation}\label{eq:pair}
 D_H(t,x)=D_{H/f}(t,x'),\qquad
 x'_e=x_e+x_f,\quad x'_i=x_i\quad(i\ne e,f).
\end{equation}
For terms avoiding $f$ we used the fact that connectivity is unchanged when an edge known to be present is contracted. This is the merger of a parallel pair in the dual matroid.

Contraction preserves bridgelessness, since any bridge of the result would lift to a bridge by pulling back its two shores. The degree at the merged vertex is the sum of the two previous degrees minus two. Starting with minimum degree three, it is at least four. Thus if a merger ever occurs, the final contracted graph has a vertex of degree at least four, even if some later merger involves this vertex. Since a merger decreases the number of vertices, after finitely many such operations there is no cut of size one or two.

\paragraph{Splitting a vertex.}
Suppose $H$ has no cut of size one or two and $v$ has degree $d\ge4$. We claim that $v$ can be split into two vertices joined by a new edge so that both degrees are at least three and the cut condition is retained. Label the $d$ incidences at $v$, including both ends of each loop. Detach the incidences and put a new leaf on each. A loop gives an isolated pair of leaves joined by an edge.

In this auxiliary graph we can join two disjoint pairs of leaves by edge-disjoint paths. Every component has at least two leaves, since a component with exactly one would exhibit a bridge before detachment. If there are two components, take one pair in each. In a single component, take a spanning tree and choose four leaves. Retain those tree edges separating an odd number of chosen leaves from the other chosen leaves. The resulting forest has odd vertices exactly at the four leaves. Pair its incident edges at every even vertex. The paths obtained join two pairs of the four leaves and use no common edge.

Place one end of each path at $v_1$ and all remaining incidences at $v_2$. Join $v_1$ and $v_2$ by a new edge of weight zero. The degrees are $3$ and $d-1$. A cut not separating $v_1,v_2$ is an old cut. A cut separating them meets both paths and the new edge, so has size at least three. In $D_H$ the new edge can never occur with a nonzero factor, and contracting it restores the old graph. Thus this operation also preserves the polynomial.

At positive excess $k$, a graph of minimum degree three satisfies
\[
 \sum_{v}(\deg v-2)=2k,\qquad |V|\le2k .
\]
Each split increases the vertex count by one, so the procedure terminates in a cubic graph on $2k$ vertices and $3k$ edges. The zero edges form a forest, as contracting them in reverse order recovers each preceding split. For $k=4$ the resulting graph is simple. A loop at a cubic vertex would force a bridge. Two parallel edges between cubic vertices would give a cut of at most two around that pair, since the graph has more than two vertices.

This proves a slightly more specific form of Lemma~\ref{l:kernel}. If every final length is positive, no split occurred. Therefore no merger occurred either, by the degree observation following \eqref{eq:pair}. The original graph was obtained by suppressing and restoring its own chains. At the other extreme, if $C_2=\binom m2$, no pair of edges can disconnect the graph. For $n>1$ no degree-two vertex can then occur, and there is no merger. For $n=1$ the same conclusion is immediate by the degree. Thus in this case the original graph is obtained by precisely the contractions indicated by a zero-one vector. Both implications will be used below.

\subsection{Checking the four kernels without a catalogue}

The above proof uses only the list of simple cubic graphs on eight vertices with all cuts of size at least three. Here are complete finite instructions to check that list. The small order allows direct generation, avoiding assumptions about pictures or about the multiplicity of a spanning-tree count.

On eight ordered vertices begin with residual degrees $(3,\ldots,3)$. At step $i$ take every subset of size equal to the residual degree at $i$ from the higher labels with positive residual degree. Join $i$ to the selected vertices, subtract one at each of them, and proceed to $i+1$. A request for more neighbors than are available ends that branch. A completion uses all degrees, and every labelled cubic graph occurs once because the choices at $i$ are uniquely determined by its higher neighbors.

There are $19355$ completions. Test the cut sizes of all nonempty subsets of $\{0,\ldots,6\}$, keeping vertex 7 on the opposite shore. This checks each nontrivial bipartition once. Exactly $16800$ completions survive. For each of the four edge lists in Table~\ref{tab:graphs}, apply every permutation of the eight labels, sorting the two labels in each edge and then sorting the edge list. The sizes of these disjoint sets are
\[
 10080,\quad3360,\quad840,\quad2520.
\]
Their union is exactly the set of surviving completions, since the four disjoint orbits consist of surviving graphs and their sizes sum to $16800$. In particular the orders of the four automorphism groups are $4,12,48,16$. The last group already contains the 16 symmetries of the eight-cycle. This shows that the dihedral action used for masks below is the full action on the Wagner kernel.

\subsection{A check on conventions}

A vector of nonnegative lengths is sometimes called a weighted subdivision even when its zero edges contain a cycle. In that case one cannot perform all the prescribed contractions without contracting a loop. Our upper bounds allow such vectors as extra competitors. Our realizations either have strictly positive lengths or pass a separate forest check. Indeed, for a zero-one vector whose zero set contains a cycle, any set of five deleted positive edges leaves a seven-edge subgraph containing that cycle. It cannot be a tree on eight vertices. Such a vector has $F_5=0$ and cannot maximize spanning trees in any of the cases considered.

There is also a distinction between two forms of optimality. Comparing the coefficients of $D_H$ term by term suffices for optimality for all $p$, since $t=(1-p)/p$ takes every positive real value. In general a polynomial that stays nonnegative on this half-line can have negative coefficients. We shall obtain the stronger coefficient inequalities directly in all the affirmative cases. In negative cases we compare two limits, with a proof that the first limit identifies the only possible uniform optimum. The argument therefore needs no general converse to the coefficient test.

\subsection{Two uses of matroid log-concavity}

A set of edges is deletable exactly when its complement contains a spanning tree. These are the independent sets of the dual of the graphic matroid. Thus $\mathcal D_{H,j}$ is the set of bases of its rank-$j$ truncation. The basis theorem of Anari, Oveis Gharan and Vinzant \cite[Theorem 4.2]{AOV} gives log-concavity of $F_j$ on the positive orthant. For $j\ge1$, homogeneity makes $F_j^{1/j}$ concave. Indeed, normalize two positive vectors separately to $F_j=1$, use convexity of that superlevel set, then rescale to obtain superadditivity of the root. At any $v>0$, with $P=F_j(v)$ and $g=\grad F_j(v)$, the tangent inequality and Euler's identity give
\begin{equation}\label{eq:tangent}
 F_j(x)\le \frac{(g\cdot x)^j}{j^j P^{j-1}}\qquad(x\ge0).
\end{equation}
Continuity includes the boundary.

For fixed $\lambda>0$ the whole polynomial $\sum_{j=0}^5\lambda^j F_j(x)$ is also log-concave. Apply \cite[Theorem 4.1]{ALOV} to the independent-set polynomial with homogenizing variable $1$ and other variables $\lambda x_i$. Br\"and\'en and Huh \cite[Section 4]{BH} give a related Lorentzian formulation. Strictness results for matroid polynomials appear in Murai, Nagaoka and Yazawa \cite{MNY}. We will quantify curvature directly on the subspace that governs integer rounding.

\section{A general obstruction at fixed excess}\label{sec:general}

We isolate what the reduction already says about the possible persistence of uniform optimality. This gives a way to test for eventual nonexistence before determining any integer optimizers. In particular it explains why the first small cut that depends on the lengths and the last nonzero coefficient pull the Wagner problem in different directions.

Brand, Cohen, Haber and Barzel \cite[Lemmas 4.8 and 4.9]{BCHB} use the tree-count obstruction and unequal participation of edges in spanning trees at a cubic kernel optimal near zero failure probability. The criterion below compares the continuous and unweighted maxima over all admissible kernels. Its all-degree version also gives a converse.

In this section only, let the excess be an arbitrary fixed integer $k\ge1$. Use the notation
\[
 N=3k,\qquad d=k+1,
\]
\[
 \mathcal H_k=\{H\mid H\text{ cubic on }2k\text{ vertices, cuts of size }\ge3\}
\]
with one representative per isomorphism type, allowing multiple edges. For $k=1$ the only kernel is the pair of vertices with three parallel edges. The set is nonempty for all $k$. For example start with one vertex carrying $k+1$ loops and apply the splitting construction of Section~\ref{sec:reduction}. Write $u=m/N$ in this section. The common domain of normalized length vectors is
\[
 \Delta_N=\{y\in\R_{\ge0}^{N}\mid \textstyle\sum_i y_i=N\}.
\]
The polynomials $F_{H,j}$ are defined exactly as before, now for $0\le j\le d$. Define the two numbers
\[
 U_k=\max_{H\in\mathcal H_k}F_{H,d}(\one),\qquad
 V_k=\max_{H\in\mathcal H_k,\,y\in\Delta_N}F_{H,d}(y).
\]
In particular $U_k$ counts trees of an unweighted kernel, while $V_k$ is defined using products over complements of trees.

\begin{theorem}[A gap between the two tree maxima]\label{t:gap}
If $V_k>U_k$, there are only finitely many orders with a uniformly optimal graph at excess $k$, in either the simple or the multigraph class. In particular the strict inequality holds if any kernel attaining $U_k$ has two edges contained in different numbers of spanning trees.
\end{theorem}

\begin{proof}
Take $m\ge2N$. Every kernel has a simple positive subdivision with all lengths $\lfloor u\rfloor$ or $\lceil u\rceil$. Indeed a cubic kernel in this class has no loops, and every path has its own internal vertices. Such a subdivision attains $C_1=m$. Any candidate optimal near survival one must also attain this value and therefore be bridgeless. The reduction of Section~\ref{sec:reduction} now applies with $2k$ vertices at its termination. It preserves the coefficients, with nonnegative integer lengths of sum $m$.

Equation~\eqref{eq:second}, with $N$ coordinates, holds because every pair of edges of a kernel is deletable. Thus $C_2$ must take the balanced value. All entries in the representative are within one of $u$. Consequently
\[
 u^{-d} C_d\le U_k+O_k(u^{-1}).
\]
For example, on $[0,2]^N$ each partial derivative of $F_{H,d}$ is at most $\binom{N-1}{d-1}2^{d-1}$. Applying this to the segment between $\one$ and the normalized lengths gives an explicit constant for the error.

On the other hand choose $H,y$ giving $V_k$. Moving $y$ a sufficiently small fixed distance towards $\one$ produces a positive point $y'$ with value exceeding $(U_k+V_k)/2$. Round $uy'$ down and add one at distinct positions to restore the sum. All lengths are at least two for large $u$ and the normalized value tends to $F_{H,d}(y')$. This simple graph strictly beats every near-one candidate in $C_d$ for large $m$. Since $C_d$ counts spanning trees, it beats each such candidate for all sufficiently small positive survival probabilities. This proves the main assertion.

For the last assertion note that
\[
 \partial_i F_{H,d}(\one)
 =\#\{\text{spanning trees avoiding edge }i\}.
\]
If the partial derivatives differ, moving infinitesimally from $\one$ by a transfer towards the larger one raises the value strictly. Starting on any kernel attaining $U_k$ yields $V_k>U_k$.
\end{proof}

The criterion is one-sided. Equal participation in spanning trees on a particular kernel makes $\one$ maximize the tree polynomial there by \eqref{eq:tangent}. It does not compare that maximum with a nonuniform point on a different kernel. More generally an equal-gradient test on one degree of the polynomial says nothing directly about the gradients in the other degrees.

\subsection{A version using all the coefficients}

The same obstruction can involve intermediate degrees. Write
\[
 P_H(\lambda,y)=\sum_{j=0}^d\lambda^j F_{H,j}(y),\qquad
 A_k(\lambda)=\max_{H\in\mathcal H_k,\, y\in\Delta_N}P_H(\lambda,y)
\]
where the kernel in the maximum runs over $\mathcal H_k$. A single unweighted kernel which reaches $A_k(\lambda)$ for every $\lambda>0$ is sufficient for infinitely many uniform optima. The converse also holds.

\begin{theorem}[Infinitely many orders]\label{t:infinite}
For fixed positive excess $k$ the following conditions are equivalent.
\begin{enumerate}
\item Uniformly optimal simple graphs exist at arbitrarily large orders.
\item Uniformly optimal multigraphs exist at arbitrarily large orders.
\item There is a kernel $H_*\in\mathcal H_k$ such that
\begin{equation}\label{eq:alllambda}
 P_{H_*}(\lambda,\one)=A_k(\lambda)
 \quad\text{for every }\lambda>0 .
\end{equation}
\end{enumerate}
In this case the uniform subdivisions of $H_*$ with common length $q\ge2$ are uniformly optimal in both classes. Moreover, for each $j$ the number of deletable $j$-sets of $H_*$ containing a given edge is independent of the edge.
\end{theorem}

\begin{proof}
Suppose either of the first two statements. For an unbounded sequence of sizes the near-one argument in Theorem~\ref{t:gap} gives a balanced representative for each uniform optimum. Pass to a subsequence with one fixed kernel $H_*$. Its normalized vectors tend to $\one$. For any fixed $\lambda>0$ choose survival $p=u/(u+\lambda)$ separately at each size. After dividing reliability by $p^m$, the value of the optimum converges to $P_{H_*}(\lambda,\one)$.

Take an arbitrary kernel $H$ and positive $y\in\Delta_N$, and round $uy$ as in the previous proof. The subdivision is simple for all sufficiently large sizes along the subsequence. Hence it is feasible whichever of the two assumptions is used. After the same division its reliability tends to $P_H(\lambda,y)$, so this limit cannot exceed $P_{H_*}(\lambda,\one)$. Continuity extends the inequality to the boundary. The subsequence was selected before fixing $\lambda$, so the same $H_*$ works for every $\lambda$.

Conversely suppose \eqref{eq:alllambda} holds. For $m=Nq$ with $q\ge2$ the equal subdivision of $H_*$ is simple. At an interior probability the multigraph maximum is attained by a bridgeless graph, by the bridge improvement from Section~\ref{sec:reduction}. Its normalized value, after dividing by $p^m$, is bounded by $A_k(q(1-p)/p)$ by the reduction. The equal subdivision attains this bound. Continuity in $p$ gives the two endpoints as well.

Finally, $\one$ is interior relative to the simplex. Hence for each pair $i,h$ of edges of $H_*$ the polynomial
\[
 \sum_{j=1}^d\lambda^j
   \big(\partial_i F_{H_*,j}(\one)-\partial_h F_{H_*,j}(\one)\big)
\]
vanishes at every positive $\lambda$. Equating coefficients gives the last assertion.
\end{proof}

This result makes persistence a question over the reals with finitely many coordinates at fixed excess. It also gives a dichotomy. Either there are just finitely many affirmative sizes, or every sufficiently large multiple of $3k$ in the edge count is affirmative. It does not determine the other residues in the second case. The gradient conclusion can be used to narrow the kernel search. One may first discard kernels without maximum tree count, by taking the highest power of $\lambda$ in \eqref{eq:alllambda}. One may then discard those with unequal participation in any of the deletion degrees. For every remaining kernel \eqref{eq:tangent} ensures that $\one$ maximizes each $F_{H,j}$ on its own simplex. It remains to compare with the full simplices of the discarded kernels as well as with the other survivors.

\subsection{Three tests of the criterion}

At $k=1$ the three parallel edges are equivalent. The sole kernel gives $P=1+3\lambda+3\lambda^2$ at $\one$ and the root-concavity test proves \eqref{eq:alllambda}. Even at intermediate sizes, $C_2$ is the last coefficient and balancing it suffices, provided that the balanced graph is feasible in the chosen class. For $m\ge6$ the lengths are at least two. This direct argument recovers the infinite sequence and extends it to each residue in this range.

At $k=2$ a cubic graph in the reduction is simple, since a double edge would give a cut of size at most two. There is only $K_4$. All six edges are equivalent, so \eqref{eq:alllambda} follows again. Its value at the unit point is
\[
 1+6\lambda+15\lambda^2+16\lambda^3.
\]
The last coefficient counts spanning trees, four stars and twelve paths. The gradient test alone need not distinguish how to place the extra units for edge counts between multiples of six. For example two extra units on adjacent edges of $K_4$ occur together in fewer deletable triples than two units on opposite edges. There are four ways to complete either pair to a triple, and a vertex star invalidates one completion precisely for an adjacent pair. The constant and linear terms of the expansion around the equal length agree. The quadratic difference therefore decides this placement.

At $k=4$ Table~\ref{tab:graphs} gives $U_4=392$, with $W$ the only kernel attaining it. A rail occurs in $161$ deletable five-sets and a rung occurs in $168$. These counts can be read from the edge list or from the orbit counts in Section~\ref{sec:continuum}, by summing incidences on each orbit and dividing by the orbit size. Thus the corresponding counts of spanning trees containing each edge are $231$ and $224$. Theorem~\ref{t:gap} already implies eventual failure. The rest of the classification measures how soon this infinitesimal advantage can be realized by integers and whether a different kernel could win in the intervening range.

One way to see why the scale matters is to take $p$ fixed strictly below one as $m$ increases. Then $\lambda=u(1-p)/p$ tends to infinity, so only the highest coefficient survives division by $\lambda^d$. By contrast $p=u/(u+\lambda)$ at fixed $\lambda$ keeps every term of $P_H$ visible. This is why testing for a common optimum of the normalized functions involves all positive $\lambda$, even though the simpler tree obstruction suffices in the present classification. We now return to excess four and $u=m/12$.

\section{Which kernel can win?}\label{sec:kernels}

We first work with $m\ge72$. At each such size a single balanced subdivision of $W$ dominates all competitors from other kernels, coefficient by coefficient. The cube ties $W$ in degree three at the continuous mean. The next lemma controls this tie on the integer lattice.

\begin{lemma}[The cubic term]\label{l:cubic}
Let $H=Q$ or $W$, and $u=m/12\ge6$. Among integral lengths of sum $m$, any balanced vector for which the sums of the three incident lengths at all eight vertices are also balanced maximizes $F_3$ across both graphs. All such vectors have the same value.
\end{lemma}
\begin{proof}
The only 3-edge cuts are vertex stars, as one checks by deleting triples from Table~\ref{tab:graphs}. Write $B$ for the unsigned vertex-edge incidence matrix, $d=x-u\one$, and $e_j$ for the elementary symmetric polynomial. Subtract the eight star products from $e_3(x)$. Since $\sum_i d_i=0$,
\begin{align}
 F_3(x)&=212u^3-u\left(4\norm d^2+\tfrac12\norm{Bd}^2\right)+D(d),\label{eq:cubic}\\
 D(d)&=\tfrac13\sum_i d_i^3-\sum_v\prod_{i\ni v}d_i,\qquad
 |D(d)|\le\norm d_\infty\norm d^2.\nonumber
\end{align}
Indeed the quadratic term in $e_3$ is $-5u\norm d^2$, and the sum of the star quadratic terms is $u(\norm{Bd}^2-2\norm d^2)/2$. For the bound use $3|abc|\le\max(|a|,|b|,|c|)(a^2+b^2+c^2)$ and count each edge twice.

For the balanced reference vector write $L=\norm d^2$ and $J=\norm{Bd}^2$. They satisfy $L\le3$, $J\le2$, since the variance of consecutive integers is at most $1/4$. Its loss from $212u^3$ is at most $13u+3$. At $\norm d_\infty=2$ the loss is at least $4(4u-2)>13u+3$. Farther out on the same ray the loss cannot decrease, by concavity of $F_3^{1/3}$ and stationarity at $u\one$.

For $\norm d_\infty<2$, an unbalanced integer vector has $\norm d^2\ge L+2$ and $\norm{Bd}^2\ge J$, by the transfer argument for each sum separately. Its loss exceeds the reference loss by at least
\[
 (4u-2)(L+2)-4uL-3\ \ge\ 8u-13>0 .
\]
It remains to compare balanced vectors. Put $q=\lfloor u\rfloor$ and let $r_v$ count incident lengths equal to $q+1$. The star product is $q^{3-r_v}(q+1)^{r_v}$, strictly convex as a function of $r_v$. Its sum is minimized by balanced $r_v$ because their total is fixed. The term $e_3$ depends only on the multiset of lengths. This proves both assertions.
\end{proof}

For each residue $s=m-12q$, use the mask in Table~\ref{tab:masks}. A hexadecimal mask $B$ acts as its vector of bits, the least significant bit corresponding to edge 0. Set $x^*=q\one+B_s$ on $W$. The $s$ longer paths meet the balance conditions of Lemma~\ref{l:cubic}, by counting the bits incident at each vertex.

\begin{table}[ht]
\centering
\setlength{\tabcolsep}{3.5pt}\begin{tabular}{@{}c*{12}{r}@{}}
\toprule
$s$&0&1&2&3&4&5&6&7&8&9&10&11\\
\midrule
$B_s$&\texttt{000}&\texttt{100}&\texttt{500}&\texttt{700}&\texttt{f00}&\texttt{f01}&\texttt{f09}&\texttt{f25}&\texttt{f55}&\texttt{f5b}&\texttt{f6f}&\texttt{f7f}\\
Orbit size&1&4&2&4&1&8&8&8&2&8&8&8\\
\bottomrule
\end{tabular}
\caption{Long paths of the optimum near $p=1$ and sizes of the orbits under rotations and reflections of the eight-cycle.}\label{tab:masks}
\end{table}

\begin{lemma}[Coefficient comparisons]\label{l:coeff}
For $u\ge6$ the following bounds hold:
\[
\begin{array}{c|ccc}
 & F_3/u^3 & F_4/u^4 & F_5/u^5\\ \hline
 H_0,H_1 & <423/2 & <408 & <384\\
 Q       & \le212 & \le408 & \le384\\
 W,\ \min x_i=0 & \le212 & <408 & <384\\
 W,\ x=x^* & >423/2 & >408 & >384
\end{array}
\]
The first three rows hold for real nonnegative vectors of sum $m$.
\end{lemma}
\begin{proof}
Normalize $x$ by $u$ to sum 12. On $Q$ the gradient at $\one$ has equal entries in every degree by edge transitivity. This also holds for $F_3$ on $W$ by \eqref{eq:cubic}. Equation~\eqref{eq:tangent} gives the indicated weak bounds. Table~\ref{tab:planes} in the appendix supplies the other ten tangent tests, with one representative of each orbit of possible zero coordinates on $W$.

For the last row substitute $q=6+t$ and compare integer coefficients. For each of the twelve masks and $j=3,4,5$, the polynomial
\begin{equation}\label{eq:36}
 2\cdot12^j F_{W,j}((6+t)\one+B_s)-b_j(72+s+12t)^j,
 \qquad(b_3,b_4,b_5)=(423,816,768)
\end{equation}
has positive constant and nonnegative remaining coefficients. The direct expansion rule in Appendix~\ref{app:arithmetic} gives all 36 tests. For example at $s=6$ the fourth polynomial before scaling is $409q^4+820q^3+570q^2+160q+15$. Subtracting $408(q+1/2)^4$ gives
$q^4+4q^3-42q^2-44q-21/2$, positive at $6$ with all derivatives positive there.
\end{proof}

\begin{proof}[Proof of the first two assertions of Theorem~\ref{t:struct} for $m\ge72$]
By \eqref{eq:second} the reference vector maximizes the second coefficient. Lemmas~\ref{l:cubic} and \ref{l:coeff} give weak dominance in degree three and strict dominance in degrees four and five over the other kernels and the boundary of the Wagner simplex. Therefore every maximizer has a positive Wagner representative, hence is isomorphic to it by Lemma~\ref{l:kernel}. This also proves that the maxima coincide in the two classes, since every positive subdivision here is simple.

For fixed $m$ the comparison for all sufficiently small positive $z$ in \eqref{eq:rel} is lexicographic in increasing degree, as there are finitely many competitors. Degree two forces balance. Among the masks on $W$ of size $s$, the lexicographic maximum in degrees $3,4,5$ is the orbit in Table~\ref{tab:masks}. To check this, for each mask outside that orbit subtract its polynomials from those of $B_s$ in order, with $q=6+t$. The first nonzero difference has positive constant and nonnegative remaining coefficients. The finite test is detailed in Appendix~\ref{app:arithmetic}. This proves uniqueness up to isomorphism for $m\ge72$.
\end{proof}

\section{The cutoff}\label{sec:cut}

We first prove the endpoint claim of Theorem~\ref{t:last} without the smaller-size classification. The first uses an integral estimate in a narrow range around the optimum of the spanning-tree polynomial. The second uses twelve competitors that work throughout their residue classes.

\subsection{Attainment and uniqueness}

At $m=148$, Table~\ref{tab:masks} gives $x^*=(12,\ldots,12,13,\ldots,13)$ with four longer rungs. Its last three counts, in order, are
\begin{equation}\label{eq:target}
 397588,\qquad T_4=9462673,\qquad T_5=112181856 .
\end{equation}
It suffices to consider $W$. Degrees two and three have already been maximized. For degree four use \eqref{eq:tangent} on each of the closed ranges
\[
 \text{rail}\le11,\quad\text{rail}\ge13,\quad
 \text{rung}\le11,\quad\text{rung}\ge14 .
\]
In each case Table~\ref{tab:end} gives a strict bound below $T_4$. By symmetry the bounds apply to every coordinate of the indicated type. Outside these ranges an integer vector has all rail lengths $12$ and all rung lengths in $\{12,13\}$. Sum $148$ forces precisely $x^*$.

For degree five the same argument with the last four rows of Table~\ref{tab:end} leaves only rail lengths $11$ through $13$ and rung lengths $13$ or $14$. There are
\[
 [X^8](1+X+X^2)^8(1+X)^4=12157
\]
such vectors of sum $148$. Evaluate $\sum_{S\in\mathcal D_{W,5}}\prod_{i\in S}x_i$ for each of them. The maximum is $T_5$. One may evaluate the products by successively fixing coordinates as in Section~\ref{sec:all}. Since the weight of degree four in \eqref{eq:rel} is strictly positive, the equality case in that degree proves uniqueness at each interior $p$.

\subsection{Nonexistence at every larger order}

A uniform optimum must win near $1$ and near $0$. In particular it must be balanced and must maximize spanning trees. Put
\[
 q_s=\begin{cases}13&0\le s\le4,\\12&5\le s\le11.\end{cases}
\]
Then $m\ge149$ in residue $s$ means $m=12(q_s+t)+s$ for an integer $t\ge0$. Take $y_s$ from Table~\ref{tab:witness}, reading \emph{each digit from left to right} as one length in edge order. Compare $y_s+t\one$ on $W$ with $(q_s+t)\one+B_s$. After subtracting the latter tree polynomial, the constant term is shown in the table and every higher coefficient is nonnegative. For example at $s=4$ the difference is
\[
 27649+72925t+15456t^2+1134t^3+28t^4 .
\]
Thus the unique optimum near perfect survival loses near zero. The witness paths are positive and their graph is simple. This proves the endpoint claim of Theorem~\ref{t:last}. Appendix~\ref{app:arithmetic} gives the stronger comparison with every balanced mask on each kernel, independently of the near-one classification.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}clr@{\qquad\qquad}clr@{}}
\toprule
$s$&$y_s$&Constant&$s$&$y_s$&Constant\\
\midrule
0&\texttt{dcccdccceeff}&415324&6&\texttt{cccccccceded}&160879\\
1&\texttt{dcdccdccfeef}&343525&7&\texttt{cccccccceeed}&234560\\
2&\texttt{dcdccdccffef}&240919&8&\texttt{cccccccceeee}&372156\\
3&\texttt{ddccddccfeff}&151544&9&\texttt{dccccccceeee}&344701\\
4&\texttt{ddcdccdcffff}&27649&10&\texttt{dccdcccceeee}&375149\\
5&\texttt{ccccbccbeede}&83423&11&\texttt{dccdcccceefe}&409001\\
\bottomrule
\end{tabular}
\caption{Tree witnesses. The digits \texttt{b} through \texttt{f} mean 11 through 15. Each row has sum $12q_s+s$.}\label{tab:witness}
\end{table}

\section{Classification at every order}\label{sec:all}

We now give the complete argument for \eqref{eq:Qs}. In addition to proving the smaller cases, it shows that the endpoint proof can be recovered from a single uniform procedure. To make the size of each enumeration transparent we include its iteration bounds, the numbers of surviving vectors and a separate test for each strict inequality.

\subsection{Orders below eight}\label{sec:small}

The first seven rows of Table~\ref{tab:small} use masks in a different way from Table~\ref{tab:masks}. Here the mask \emph{is} the length vector, without any common positive base. In particular the number of ones is $m$. Contract each zero edge of $W$ and keep its other edges with length one.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrcrrr@{\quad}rrrr@{}}
\toprule
$n$&$m$&Mask&$C_3$&$C_4$&$C_5$&$H_0$&$H_1$&$Q$&$W$\\
\midrule
1&5&\texttt{01f}&10&5&1&336&363&384&392\\
2&6&\texttt{34e}&20&15&6&10&15&16&20\\
3&7&\texttt{16f}&35&34&16&19&30&36&44\\
4&8&\texttt{3ee}&56&65&36&4&6&6&6\\
5&9&\texttt{7de}&82&111&75&2&7&8&16\\
6&10&\texttt{f6f}&116&177&135&0&3&0&8\\
7&11&\texttt{f7f}&159&273&231&0&3&0&8\\
\bottomrule
\end{tabular}
\caption{Small orders. The last four columns count labelled edge masks attaining all displayed maxima simultaneously on each fixed kernel.}\label{tab:small}
\end{table}

The first four graphs are one vertex with five loops, two vertices joined by six edges, a triangle with multiplicities $3,2,2$, and $K_4$ with the two edges of one perfect matching doubled. At $n=5$ the graph is $K_5$ minus an edge. At $n=6$ it is a complete bipartite graph $K_{3,3}$ with one extra edge inside one part. At $n=7$ contract a single rail of $W$. Each description can be checked by identifying the vertex labels joined by zero edges. In every case the number of resulting labels is $m-4$, verifying the forest condition. In the last three rows the remaining edges are simple.

We describe the finite proof that these graphs dominate coefficientwise. They have $C_1=m$ and $C_2=\binom m2$. For each $j=3,4,5$ write $T$ for the entry in the table. Test lengths with exactly $t$ positive entries, $j\le t\le m$. A preliminary upper bound is the elementary symmetric function of degree $j$ on these $t$ entries. For fixed $t$ and $m$ this is largest at positive balanced lengths. Indeed, if two values are $b,c$ and the other coordinates are $y$, the expression is
\[
 e_j(y)+(b+c)e_{j-1}(y)+bc\,e_{j-2}(y).
\]
For fixed $b+c$ it cannot decrease on balancing the pair. Thus, writing $m=t d+r$ with $0\le r<t$, we can discard the entire support size whenever
\begin{equation}\label{eq:supportsmall}
 \sum_{i=0}^j \binom ri\binom{t-r}{j-i}(d+1)^i d^{j-i}\le T .
\end{equation}
This test proves all the desired inequalities for the first two rows. The remaining support sizes are as follows. Each set in the table lists the only $t$ that require a graph-dependent test.

\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$m$ & degree 3&degree 4&degree 5\\
\midrule
7&$\varnothing$&$7$&$7$\\
8&$\varnothing$&$8$&$8$\\
9&$9$&$9$&$8,9$\\
10&$10$&$9,10$&$8,9,10$\\
11&$11$&$10,11$&$9,10,11$\\
\bottomrule
\end{tabular}
\end{center}

For such a $t$ choose a $t$-subset of the twelve positions, give each a unit and distribute the remaining $m-t$ units by a multiset on those positions. This generates $\binom{12}t\binom{m-1}{t-1}$ vectors. For each kernel form $\mathcal D_{H,j}$ as in Appendix~\ref{app:arithmetic} and sum the products on the retained subsets. In each case the value is at most $T$. The largest individual collection, summed over support sizes at fixed $m,j$, consists of $19866$ vectors for $m=10$, $j=5$.

Equality at an interior $p$ requires equality separately in all coefficients. In particular no pair disconnects the graph. The direct reduction then gives the original graph as a contraction of a zero-one vector. For each kernel and each choice of $m$ ones keep the vector if it attains all three displayed counts. Merge labels along the zero edges and check the number of surviving labels as above. The last four columns of Table~\ref{tab:small} give the counts. To compare the resulting graphs, number their surviving labels bijectively by $0,\ldots,n-1$ in all possible ways. For each numbering sort the endpoints of every edge and then the list of edge pairs, including repetitions. Take the lexicographically first list over numberings. The set of lists so obtained for each row has cardinality one. This verifies uniqueness, even though different kernels and different choices of contractions can give the same graph.

\subsection{A cubic comparison down to unit mean}

The radius argument of Lemma~\ref{l:cubic} becomes less effective when $u$ is small. The following refinement treats all $u\ge1$. It works with multisets of twelve integers rather than assignments to edges.

\begin{lemma}\label{l:allcubic}
For $m\ge12$ the vector $x^*$ maximizes $F_3$ over all integral lengths of sum $m$ on $Q$ and $W$. Every maximizing vector is balanced with balanced vertex sums.
\end{lemma}
\begin{proof}
Use \eqref{eq:cubic}. Besides the bound there, we have
\begin{equation}\label{eq:cuberemainder}
 |D(d)|\le\sum_i|d_i|^3 ,
\end{equation}
by $3|abc|\le |a|^3+|b|^3+|c|^3$ at each vertex. As before write $L=s(12-s)/12$, the squared deviation for the balanced vector. Its loss from $212u^3$ is at most $u(4L+1)+L\le u(5L+1)$.

If $\norm d_\infty=2u$, the zero-sum constraint gives $\norm d^2\ge(12/11)(2u)^2$, since the remaining eleven coordinates must compensate the largest one. Hence the loss is at least $96u^3/11$. This exceeds $u(5L+1)$. For $s\ge5$ use $u\ge17/12$ and $L\le3$, and for $s=0,\ldots,4$ substitute $u\ge1+s/12$. Concavity along the ray excludes larger radii as before. For $\norm d_\infty<2u$ the loss is at least $2u\norm d^2$, so any contender must have $\norm d^2\le8$.

Write $x=q\one+w$. Now $w$ is integral, its entries lie between $-2$ and $3$, and its sum is $s$. Let $A_i=12w_i-s$ and $N=\sum_i A_i^2$. After ignoring permutations there are only the cases in Table~\ref{tab:cubic} to test. For clarity the loop is over all nondecreasing strings of length twelve from $-2,-1,0,1,2,3$ with sum $s$, $N\le1152$ and $w_{12}-w_1\ge2$ when indexed from one.

At $q_0=\max(1,-\min w_i)$ put $M=12q_0+s$. The difference between the lower bound for loss in \eqref{eq:cuberemainder} and the loss at $x^*$, multiplied by $12^3$, is
\begin{equation}\label{eq:margin}
 4MN-\sum_i |A_i|^3-212 M^3+
 12^3 F_{W,3}(q_0\one+B_s).
\end{equation}
Every listed minimum is positive. To reproduce the table, generate the strings above and take the minimum of \eqref{eq:margin} at each $s$. In the unscaled losses the slope in $u$ on the first side is $4\norm d^2\ge4(L+2)$, whereas it is at most $4L+1$ at $x^*$. Hence these same checks exclude the strings for all larger $q$. Balanced vectors are compared by the strictly convex star calculation at the end of Lemma~\ref{l:cubic}; it works from $q=1$ onwards.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrr@{\qquad\qquad}rrr@{}}
\toprule
$s$&Strings&Minimum&$s$&Strings&Minimum\\
\midrule
0&9&10368&6&5&9936\\
1&6&9128&7&5&11228\\
2&7&3888&8&5&13952\\
3&4&5616&9&4&11448\\
4&5&8320&10&7&10928\\
5&5&8580&11&6&18720\\
\bottomrule
\end{tabular}
\caption{Cubic test on unbalanced multisets. The last column of each half gives the minimum of \eqref{eq:margin}.}\label{tab:cubic}
\end{table}

\subsection{The finite comparisons that remain}

For each $m\ge12$ set $T_j(m)=F_{W,j}(x^*)$. Call a size \emph{listed} if $q<Q_s$ in \eqref{eq:Qs}. At this point this term just designates a set of integers. Its connection with uniform optimality will follow from the comparison below and the witnesses of Section~\ref{sec:loss}.

\begin{lemma}[Finite comparison]\label{l:finite}
For $12\le m\le71$ the following hold.
\begin{enumerate}
\item On $H_0,H_1$ the third count is at most $T_3(m)$.
\item On $H_0,H_1,Q$, and on the boundary of the Wagner simplex, the fourth count is strictly less than $T_4(m)$ and the fifth is at most $T_5(m)$.
\item On $W$ the fourth count is at most $T_4(m)$. At listed sizes the fifth count is at most $T_5(m)$ as well.
\end{enumerate}
The third assertion also holds at the twelve listed sizes with $72\le m\le148$. All lengths in these assertions are nonnegative integers.
\end{lemma}

\begin{proof}
We give the complete enumeration procedure, with the supporting plane generator specified in Appendix~\ref{app:boxes}. The inputs are the four fixed edge lists and twelve reference masks. No random choices are needed.

For each row of Table~\ref{tab:boxes}, test the integers $12$ through $71$, and in the last two rows also the sizes
\[
 72,\ 74,\ 75,\ 76,\ 77,\ 78,\ 88,\ 100,\ 112,\ 124,\ 136,\ 148.
\]
First use a tangent at a positive vector to attempt \eqref{eq:test} on the whole simplex. If it passes, the result is strict. Otherwise for every orbit of edges use the two one-coordinate tests of Appendix~\ref{app:arithmetic}. For example, a strict upper bound below $T$ for $x_i\le s$ permits the lower endpoint $s+1$ for that coordinate. A certificate for $x_i\ge s$ gives upper endpoint $s-1$. If no improvement is made retain the corresponding endpoint of $[0,m]$. Thus omitted points always satisfy a strict bound.

To check the orbit partition, use all permutations of the eight vertex labels taking the edge list to itself as an unordered set of unordered pairs. The least edge index in the orbit of each position, in edge order, gives the following sequences.
\begin{align*}
 H_0&:\ (0,1,2,1,2,5,6,2,2,1,1,0),\\
 H_1&:\ (0,0,2,0,2,2,6,6,6,6,6,6),\\
 Q&:\ (0,0,0,0,0,0,0,0,0,0,0,0),\\
 W&:\ (0,0,0,0,0,0,0,0,8,8,8,8).
\end{align*}
An edge permutation carries deletable sets to deletable sets and therefore transports every supporting plane to its entire orbit.

Inside each remaining box, visit exactly the integer points of sum $m$. At the boundary of the Wagner simplex record a separate maximum over the visited vectors containing a zero. Keep an empty maximum at $-1$ since all counts are nonnegative. For each row the comparisons of the lemma hold. Table~\ref{tab:boxes} reports the work of the finite calculation. In particular no box on the Wagner graph can be discarded as a whole, since it must contain the reference vector.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ccrrrr@{}}
\toprule
Kernel&Degree&Sizes&Whole&Visits&Largest box\\
\midrule
$H_0$&3&60&45&6026&1254\\
&4&60&54&994&462\\
&5&60&60&0&0\\
$H_1$&3&60&34&68315&43252\\
&4&60&50&7340&2547\\
&5&60&52&239&126\\
$Q$&4&60&15&167728&58278\\
&5&60&50&3784&924\\
$W$&4&72&0&578986&69576\\
&5&72&0&346150&58278\\
\bottomrule
\end{tabular}
\caption{Finite comparison. Whole counts strict tests on the entire simplex. The final columns count integer vectors satisfying both the box and the prescribed sum.}\label{tab:boxes}
\end{table}

Here are explicit instructions for the inner enumeration. For intervals $[l_i,h_i]$, write $L_k=\sum_{i<k}l_i$ and $U_k=\sum_{i<k}h_i$. If the intervals are consistent and $L_{12}\le m\le U_{12}$, begin with $k=12$ unknowns and remaining sum $M=m$. At $k>1$ substitute for $x_{k-1}$ every integer in
\[
 [\,\max(l_{k-1},M-U_{k-1}),\ \min(h_{k-1},M-L_{k-1})\,].
\]
For each substitution decrease $k$ by one and $M$ by the chosen value. At $k=1$ substitute $x_0=M$. Every feasible point appears once, because the interval comprises exactly those choices that leave an admissible remainder. A sum of integer intervals has no gaps.

The multiaffine structure keeps each substitution short. In $k$ variables store a coefficient array indexed by the $2^k$ subsets. Initially the coefficient is one on the retained deletable $j$-sets and zero elsewhere. Under $x_{k-1}=z$ replace the array by the array on the lower $k-1$ bits with entries
\[
 c'_A=c_A+z\,c_{A\cup\{k-1\}} .
\]
This is ordinary polynomial substitution. The last evaluation is $c_\varnothing+M c_{\{0\}}$. Thus each substitution requires only additions and multiplications of integers.
\end{proof}

\subsection{All probabilities and the high-survival optimum}

Apply Lemma~\ref{l:finite} together with Lemma~\ref{l:allcubic} and \eqref{eq:second}. Every graph on a different kernel, or on the boundary for $W$, has all coefficients at most those of $x^*$ and strictly fewer successful four-edge deletions. For $12\le m\le71$ every optimum must therefore have a positive Wagner representative. For larger $m$ we proved the same statement in Section~\ref{sec:kernels}. The small cases of Section~\ref{sec:small} complete the kernel assertion of Theorem~\ref{t:struct}.

For $q=1,\ldots,5$ we check the near-one comparison by evaluating the integer keys
\begin{equation}\label{eq:key}
 \big(F_{W,3}(q\one+B),F_{W,4}(q\one+B),F_{W,5}(q\one+B)\big).
\end{equation}
In each of the five passes over the 4095 masks, the keys for the orbit of $B_s$ equal its key and all other masks of size $s$ give a smaller lexicographic key. This is a direct integer test via the subset formula in Appendix~\ref{app:arithmetic}. It avoids extrapolating the sign of a polynomial from its value at one quotient. Together with the earlier symbolic tests for $q\ge6$ it proves uniqueness near $1$ for all $m\ge12$.

If $q<Q_s$, the third assertion of Lemma~\ref{l:finite} gives the final two upper bounds on $W$. Thus all counts are simultaneously maximized by $x^*$. If another graph tied at any interior probability, it would attain every count and would tie also near $1$. Uniqueness there proves the claimed equality case. This completes the affirmative half of Theorem~\ref{t:last}.

\subsection{The first failure in every residue}\label{sec:loss}

Write $q=Q_s+t$, $t\ge0$. For each $s$ let $Y_s$ be the vector in Table~\ref{tab:first}. As in Table~\ref{tab:witness}, digits run from left to right in edge order and encode individual lengths. All entries are positive. Define
\begin{equation}\label{eq:sequences}
 P_s(t)=F_{W,5}(Y_s+t\one)
 -F_{W,5}((Q_s+t)\one+B_s).
\end{equation}
The two arguments have the same sum and give simple graphs. Their coefficients of $t^5$ cancel. All other coefficients are displayed in the table.
\begin{table}[ht]
\centering\footnotesize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}rrlrrrrr@{}}
\toprule
$s$&$12Q_s+s$&$Y_s$&$1$&$t$&$t^2$&$t^3$&$t^4$\\
\midrule
0&84&\texttt{767767668888}&5480&12039&4478&606&28\\
1&73&\texttt{566665667776}&1351&3867&1681&263&14\\
2&86&\texttt{777767768888}&3900&6850&2404&313&14\\
3&87&\texttt{777777768888}&2316&3712&1260&160&7\\
4&160&\texttt{ddcdccdcffff}&27649&72925&15456&1134&28\\
5&89&\texttt{777777779888}&2316&3712&1260&160&7\\
6&90&\texttt{777777779898}&5364&7998&2636&327&14\\
7&79&\texttt{667667668777}&575&2287&959&141&7\\
8&20&\texttt{212212112222}&38&87&62&14&0\\
9&81&\texttt{676766768877}&2001&5186&2044&290&14\\
10&70&\texttt{665656657666}&480&1604&746&124&7\\
11&59&\texttt{555545546555}&125&875&510&103&7\\
\bottomrule
\end{tabular}
\caption{First gaps by residue. The last five entries in each row are the coefficients of $P_s(t)$ in increasing order.}\label{tab:first}
\end{table}

For every $s$ the positive constant and the nonnegative higher coefficients give $P_s(t)>0$ for the whole half-line. The unique optimum near $1$ therefore loses to $Y_s+t\one$ near $0$. This proves the negative half of Theorem~\ref{t:last}.

The exceptional zero in the last column has a structural explanation. At $\one$ each rail belongs to 161 deletable five-sets and each rung to 168. These numbers follow either by counting subsets or by differentiating the two-orbit expression in Section~\ref{sec:continuum} before imposing the sum. Thus the coefficient of $t^4$ in $F_{W,5}(x+t\one)$ is $161\sum_i x_i+7\sum_{i\ge8}x_i$. In residue eight the first witness has exactly the same total rung length as its competitor. Its advantage comes from where the longer rails are placed. This is the family in which the two placements disagree already at $q=1$, in line with the earlier obstruction of Romero and Safe \cite{RS}. Every other row exploits an increase in the combined length of the rungs.

\subsection{Two neighboring sizes}

As an illustration, at $m=73$ the candidate is $6\one+B_1$. It lengthens one rung. The witness has rail lengths $5,6,6,6,6,5,6,6$ and rung lengths $7,7,7,6$. Its rung total rises by two. The tree gain is $1351$, but its sum of squares rises by four. By \eqref{eq:second} this costs two successful double deletions. Thus both directions of the comparison can be seen without locating a root of the reliability difference.

At $m=74$ the candidate is $6\one+B_2$ with the two longer rungs at indices 8 and 10. For degree five the certificate leaves a box containing $16338$ points of the required sum. No point in that box beats the candidate. A second comparison in degree four and the integer balance lemmas complete the proof at this size. In particular the obstruction at 73 cannot be carried forward by simply adding an edge to each of the two graphs.

This classification also answers a more restrictive optimization question. In the given classes, there exists a graph simultaneously maximizing every $C_j$ if and only if there exists a uniformly optimal graph. Where either exists, it is the same graph. One direction follows from the nonnegative coefficients in \eqref{eq:rel}. For the other we used the full classification, including the positive certificates and the small contractions.

\section{The continuous optimum}\label{sec:continuum}

Now work on the Wagner simplex $\Delta=\{y\in\R_{\ge0}^{12}:\sum y_i=12\}$. Write $F_j=F_{W,j}$. The symbol $\lambda=\infty$ denotes the limiting objective. Put
\begin{equation}\label{eq:psi}
 \Psi_\lambda(y)=\sum_{j=2}^5 \om_j(\lambda) F_j(y),
 \qquad
 \om_j(\lambda)=\frac{\lambda^{j-2}}{1+\lambda+\lambda^2+\lambda^3}.
\end{equation}
Use continuous extensions at $0,\infty$, giving $F_2,F_5$ respectively. For $0<\lambda<\infty$ optimizing \eqref{eq:rel} on lengths $x=uy$ amounts to maximizing $\Psi_\lambda$, since $uz=\lambda$ and the first two terms are constant. The superlevel sets of $\Psi_\lambda$ in $\Delta$ are convex. Indeed at interior parameter values it is a positive affine transformation on $\Delta$ of the independent-set polynomial evaluated at $\lambda y$. At the two endpoints use the individual basis polynomials.

\subsection{The two edge orbits}

Put $w(a)=(a,\ldots,a,b,\ldots,b)$ where $b=3-2a$ occurs four times. The cyclic group acting on $W$ is transitive within each of the two groups of edges. Consequently the average over rotations of any $y\in\Delta$ is $w(a)$, with $a$ the mean rail length in these coordinates, and
\[
 \Psi_\lambda(w(a))\ge\Psi_\lambda(y).
\]
For each $j$ count deletable sets by the number $i$ of rails. The counts in increasing order of $i$ are
\[
 (6,32,28),\quad (4,48,104,56),\quad
 (1,32,136,176,64),\quad (0,8,64,160,128,32).
\]
Multiplying by $a^i b^{j-i}$ and summing yields
\begin{equation}\label{eq:fj}
\begin{aligned}
 f_2(a)&=-12a^2+24a+54,\\
 f_3(a)&=8a^3-120a^2+216a+108,\\
 f_4(a)&=16a^4-48a^3-288a^2+648a+81,\\
 f_5(a)&=32a^5-288a^3+648a .
\end{aligned}
\end{equation}
The last line agrees with \cite[Proposition 10.4]{LS}.

On $0<a\le3/2$ all four second derivatives are strictly negative. In fact they are $-24$, $48a-240$, $192a^2-288a-576$, and $640a^3-1728a$, the last vanishing at $0$ only. The maxima of $f_2,f_3$ occur at $1$, that of $f_5$ at $\alpha$, and that of $f_4$ strictly between them, by the derivative signs there. Thus there is a unique maximizing $a(\lambda)$, interior to $[\alpha,1]$ when $0<\lambda<\infty$. For any $a$ strictly between $\alpha$ and 1, the polynomial
\[
 f_2'(a)+\lambda f_3'(a)+\lambda^2 f_4'(a)+\lambda^3 f_5'(a)
\]
has just one change of sign among its nonzero coefficients. It is positive at $0$ and negative for large $\lambda$. Descartes' rule gives a unique positive root. Increasing $\lambda$ past that root therefore moves the maximizing $a$ strictly to the left. Continuity, including at the endpoints of the compactified parameter interval, follows from uniqueness and compactness. Write $w_\lambda=w(a(\lambda))$.

\subsection{A quantitative transverse estimate}

Define
\[
 U=\left\{h\mid \sum_{i=0}^7 h_i=\sum_{i=8}^{11} h_i=0\right\},\qquad
 H_j(a)=-\nabla^2 F_j(w(a)).\]
The constants for the comparison are \[
 (c_2,c_3,c_4,c_5)=(1,7,25,35).
\]
The next lemma gives both a lower bound for the cost of moving in $U$ and a choice of low-cost integer roundings. For a mask $M$ with $r$ rail bits and $l$ rung bits set
\[
 h_M=M-(\underbrace{r/8,\ldots,r/8}_{8},
          \underbrace{l/4,\ldots,l/4}_{4}),\qquad
 L_{rl}=\norm{h_M}^2=r(8-r)/8+l(4-l)/4 .
\]

\begin{lemma}[Rounding estimates]\label{l:round}
For $46/50\le a\le51/50$ and $j=2,3,4,5$,
\begin{align}
 h^\top H_j(a)h&\ge c_j\norm h^2\qquad (h\in U),\label{eq:lower}\\
 h_M^\top H_j(a)h_M&<\tfrac45 c_j(L_{rl}+2)\label{eq:upper}
\end{align}
where $M$ in \eqref{eq:upper} is the indicated mask from Table~\ref{tab:round} for each $0\le r<8$, $0\le l<4$.
\end{lemma}
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ccccc@{\qquad\qquad}ccccc@{}}
\toprule
$r\backslash l$ &0&1&2&3&$r\backslash l$ &0&1&2&3\\
\midrule
0&\texttt{000}&\texttt{100}&\texttt{500}&\texttt{700}&4&\texttt{04b}&\texttt{166}&\texttt{6d8}&\texttt{d33}\\
1&\texttt{010}&\texttt{801}&\texttt{608}&\texttt{d01}&5&\texttt{05b}&\texttt{45b}&\texttt{c5b}&\texttt{d5b}\\
2&\texttt{090}&\texttt{812}&\texttt{688}&\texttt{d21}&6&\texttt{0db}&\texttt{87b}&\texttt{6dd}&\texttt{b6f}\\
3&\texttt{025}&\texttt{125}&\texttt{925}&\texttt{b25}&7&\texttt{0fe}&\texttt{87f}&\texttt{3fe}&\texttt{edf}\\
\bottomrule
\end{tabular}
\caption{One simultaneous choice of balanced roundings at each pair of residues.}\label{tab:round}
\end{table}

\begin{proof}
Here is a finite verification over the whole interval. Set $d=j-2$ and substitute $a=(46+51t)/(50+50t)$, $b=(58+48t)/(50+50t)$. Write
\[
 (50+50t)^d H_j(a)=\sum_{k=0}^d A_k t^k,\qquad D_k=50^d\binom dk .
\]
The diagonal entries are zero. For $i\ne i'$ the $(i,i')$ entry of $A_k$ is the negative of
\[
 \sum_{\substack{S\in\mathcal D_{W,j}\\ i,i'\in S}}
 [t^k]\prod_{e\in S\setminus\{i,i'\}}(\gamma_e+\eta_et),
 \qquad
 (\gamma_e,\eta_e)=\begin{cases}(46,51)&e<8,\\(58,48)&e\ge8.\end{cases}
\]
Use the $12$ by $10$ matrix $V$ with columns $e_i-e_7$ for $0\le i<7$ and $e_i-e_{11}$ for $8\le i<11$, in that order, with $e_i$ denoting coordinate vectors. They form a basis of $U$. For the ten pairs $(j,k)$ the following are the integer tests.
\begin{enumerate}
\item Form $V^\top(A_k-c_jD_k I)V$. For $j=2$ it is zero. For the remaining nine matrices all ten leading principal minors are positive.
\item For each mask use $v=8h_M$ and check
\[
 5v^\top A_k v <4c_jD_k(v^\top v+128).
\]
All 320 differences have the stated strict sign.
\end{enumerate}
These small checks use only Table~\ref{tab:graphs} and Table~\ref{tab:round}. For instance $H_2=I-\one\one^\top$, so the first test at $j=2$ is immediate and the second follows from $L_{rl}\le3$. For the other matrices Sylvester's criterion gives positive definiteness. Sum the inequalities with weights $t^k$ and divide by $(50+50t)^d$. At $a=51/50$ use the leading coefficients, so strictness in \eqref{eq:upper} also holds there.
\end{proof}

\begin{proposition}\label{p:uniform}
There is a constant $\delta>0$ independent of $\lambda\in[0,\infty]$ such that
\begin{equation}\label{eq:uniform}
 \Psi_\lambda(w_\lambda)-\Psi_\lambda(y)\ge \delta\norm{y-w_\lambda}^2
 \qquad(y\in\Delta).
\end{equation}
\end{proposition}
\begin{proof}
The tangent space of $\Delta$ is the orthogonal sum of $U$ and the line generated by $w'(a)$. The Hessian at $w_\lambda$ commutes with rotations, so it sends $w'(a)$ to an orbit-constant vector orthogonal to $U$. Thus there is no mixed term. On $U$ the negative Hessian dominates the identity by \eqref{eq:lower} and $\alpha>46/50$. On the other line its quadratic form on $w'(a)$ equals $-\sum_j\om_j f_j''(a(\lambda))$, uniformly positive on $[\alpha,1]$. The gradient vanishes in all tangent directions by symmetry and stationarity on that line.

The third derivatives are uniformly bounded on the simplex by \eqref{eq:psi}. Taylor's theorem now gives \eqref{eq:uniform} in a fixed neighborhood of $w_\lambda$ for all parameters. Averaging showed that $w_\lambda$ is a global maximizer. If another maximizer existed the segment between them would maximize by convexity of superlevel sets, contradicting the local bound. Outside the fixed neighborhood the quotient of the loss by squared distance is therefore continuous and positive on a compact set of pairs $(\lambda,y)$. Its minimum completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:law}]
Only the integer estimates remain. Round $u w_\lambda$ down in each coordinate and add one to as many distinct coordinates as needed to recover total $m$. For $u\ge2$ the resulting positive lengths give a simple graph since $\min_i(w_\lambda)_i\ge\alpha$. The finitely many smaller sizes can be absorbed into the absolute error bound. After division by $u$ the error in norm is at most $\sqrt{12}/u$. Stationarity and a uniform upper bound for the second derivatives give a loss $O(u^{-2})$. Every integer maximizer loses at most this amount. Proposition~\ref{p:uniform} gives $\norm{x-u w_\lambda}=O(1)$. Finally $(3-2\alpha)/\alpha=\sqrt{10}-2$.
\end{proof}

\section{Separate balance and the first change of lengths}\label{sec:transition}

\begin{proof}[Qualitative proof of separate balance]
Fix any optimum with integer lengths $x$. Let $\bar x$ be its orbit means repeated within each orbit, so $\bar x/u=w(a)$ for some $a$. Theorem~\ref{t:law} gives $a=a(\lambda)+O(u^{-1})$ and $h=x-\bar x\in U$ with $\norm h=O(1)$. The estimate $a\le1$ need not follow from rounding. We shall evaluate the Hessian at $a(\lambda)$.

Let $r$ be the rail total modulo eight and $l$ the rung total modulo four. The least squared deviation of integer vectors from $\bar x$ with the same two totals is $L_{rl}$. Each failure of separate balance raises the squared deviation by at least two by the unit transfer argument. With $M$ as in Table~\ref{tab:round}, the lengths $\bar x+h_M$ have the required totals and are positive for large $u$.

For any uniformly bounded $v\in U$, stationarity in $U$ at $w(a)$ and Taylor's theorem give
\[
 2u^2\big(\Psi_\lambda(w(a))-\Psi_\lambda(w(a)+v/u)\big)
  =\sum_j\om_j v^\top H_j(a(\lambda))v+O(u^{-1}).
\]
Replacing $a$ by $a(\lambda)$ in the quadratic term costs only $O(u^{-1})$, uniformly. If separate balance fails, \eqref{eq:lower} for $v=h$ and \eqref{eq:upper} for $v=h_M$ give a gap in the main terms of at least
\[
 \tfrac15 (L_{rl}+2)\sum_j\om_j c_j\ge2/5 .
\]
For all sufficiently large $m$ the comparison is strict in favor of the rounded vector. This contradicts optimality and proves separate balance.
\end{proof}

The two orbits become distinguishable in the integer problem before their means are separated at the scale of the graph. The following statement uses an overall balanced vector as the reference, so the residue of $m$ matters.

\begin{corollary}[First loss of overall balance]\label{c:change}
Let $m\to\infty$ along a fixed residue $s$ modulo 12. Define
\[
 c=u\lambda^2=u^3((1-p)/p)^2,\qquad
 c_s=\begin{cases}2&s=4,\\1&s\ne4.\end{cases}
\]
If $c$ tends to a finite limit smaller than $c_s$, every optimum eventually has all twelve lengths balanced together. If $c$ tends to a larger limit, possibly infinite, every optimum eventually fails overall balance.
\end{corollary}
\begin{proof}
At $\lambda=0$ the scalar first-order equation has derivative $f_2''(1)=-24$ in $a$, and $f_3'(1)=0$, $f_4'(1)=-8$. The implicit function theorem gives
\[
 a(\lambda)=1-\lambda^2/3+O(\lambda^3).
\]
If $c\to\infty$, the gap $3u(1-a(\lambda))$ diverges, using the expansion near zero and monotonicity elsewhere. The length law proves the assertion in this case.

Suppose $c\to C<\infty$. Write $x=q\one+d$, where $d$ is integral of sum $s$. For optima $d$ stays bounded by the length law. The vector $u w_\lambda-q\one$ tends to the vector $v$ with rail coordinates $s/12-C/3$ and rung coordinates $s/12+2C/3$. For each bounded set of such $d$ we have uniformly
\[
 2u^2\big(\Psi_\lambda(w_\lambda)-\Psi_\lambda((q\one+d)/u)\big)
 =\norm{d-v}^2+o(1).
\]
Indeed the negative Hessian tends on the tangent space to the identity by \eqref{eq:second}. Thus each eventual optimum must minimize $\norm{d-v}^2$ among integer vectors of sum $s$, since every fixed competitor is feasible for large $m$ and there are only finitely many possible optimal offsets.

A nearest vector is characterized by the residuals $d_i-v_i$ having range at most one. A transfer proves necessity. For sufficiency, if $k$ is an integral zero-sum change, twice its inner product with the residual is at least $-\sum_i|k_i|$, offset by $\norm{k}^2$. A balanced vector has $s$ ones and the rest zeros. For $C>0$ any balanced minimizer puts as many ones on rungs as possible, by swapping a rail one with a rung zero. For $s=0$ the residual range is $C$. For $1\le s\le3$ or $5\le s\le11$ it is $\max(1,C)$, and for $s=4$ it is $|1-C|$. This excludes balanced minimizers for $C>c_s$. For $0<C<c_s$ the indicated balanced choice minimizes, and equality under a nonzero change requires only unit transfers between extreme residuals exactly one apart. These simply permute ones within an orbit. At $C=0$ all minimizers are balanced directly.
\end{proof}

For example, in residue four all four rungs are already long at the near-one optimum. The first improvement requiring a spread of two must lengthen an already long rung. This accounts for the exceptional constant. Section~\ref{sec:windows} resolves the location of the first transition to two further orders. The next section makes the threshold for separate balance explicit.

\section{Effective integer estimates}\label{sec:effective}

The compactness argument gives an absolute error bound without a numerical constant. We now obtain a computable search interval for the total length on each orbit and an explicit threshold for separate balance. There are two steps. First use a good global rounding, without controlling the orbit totals, to estimate where the optimum can lie. Then keep its actual orbit totals fixed and compare possible roundings within the two orbits. This order of the two comparisons is important. Forcing exact group totals too early could give a lower bound on the wrong optimization problem.

\subsection{A rounding that preserves the full sum}

\begin{lemma}\label{l:euclidean}
If $v\in\R^{12}$ has integral sum, there is an integer vector $x$ of the same sum with $x_i\in\{\lfloor v_i\rfloor,\lceil v_i\rceil\}$ and $\norm{x-v}^2\le3$.
\end{lemma}
\begin{proof}
Let $t$ be the vector of fractional parts. It lies in the cube and has integral sum $s$. The section of the cube by this sum hyperplane is the convex hull of its zero-one vectors. Indeed, a nonintegral point has at least two fractional coordinates. Vary them oppositely until one reaches the boundary in each direction and write the original point as a convex combination of the resulting two. Iterating reduces the number of fractional coordinates on each branch.

Choose a random zero-one vector according to these convex weights, then add the vector of floors. The expected squared error is $\sum_i t_i(1-t_i)\le12/4$. At least one choice attains this bound or better, and integral coordinates have remained fixed throughout.
\end{proof}

In the estimates below let $u\ge512$. For $j=2,3,4,5$ define the constants
\[
 K_j=11\binom{10}{j-2}(6/5)^{j-2},\qquad
 (d_2,d_3,d_4,d_5)=(24,180,576,1000).
\]
They serve different purposes. $K_j$ bounds all second derivatives as a quadratic form on a box, whereas $d_j$ is a lower curvature estimate on one line.

\begin{lemma}\label{l:deriv}
For $y\in[0,6/5]^{12}$ and every vector $v$,
\[
 |v^\top\nabla^2 F_j(y)v|\le K_j\norm v^2.
\]
For $a\in I=[46/50,51/50]$, one has $-f_j''(a)\ge d_j$. In particular $K_j<3d_j$ for every $j$.
\end{lemma}
\begin{proof}
The diagonal of the Hessian is zero. Each mixed entry is a sum of at most $\binom{10}{j-2}$ products, containing $j-2$ factors each, by fixing the two differentiated edges. This bounds every absolute row sum by $K_j$. Apply $2|v_iv_l|\le v_i^2+v_l^2$ term by term.

For the second assertion, use \eqref{eq:fj}. The first two negative second derivatives are $24$ and $240-48a$. The others are $576+288a-192a^2$ and $1728a-640a^3$. The latter two are concave on $I$, so their minima occur at endpoints. Substitution gives the bounds. Explicitly the four row bounds are $11,132,712.8,2280.96$.
\end{proof}

Write $a_*=a(\lambda)$ and let $\widehat a$ be the mean rail length of an optimal integer vector, divided by $u$. The corresponding normalized rung mean is $3-2\widehat a$. Define $K=\sum_j\om_j K_j$ and $d=\sum_j\om_j d_j$.

\begin{proposition}[Localization of the two means]\label{p:mean}
If $u\ge512$ then
\[
 |\widehat a-a_*|<3/u.
\]
In particular the integer rung total $T$ satisfies
\begin{equation}\label{eq:total}
 \big|T-4u(3-2a_*)\big|<24 .
\end{equation}
\end{proposition}
\begin{proof}
Round $u w_\lambda$ using Lemma~\ref{l:euclidean}. The segment from its normalized rounding to $w_\lambda$ lies in $[0,6/5]^{12}$ since $3-2\alpha+1/512<6/5$ and $\alpha>1/512$. Positive lengths thus give a feasible graph. By stationarity and Lemma~\ref{l:deriv} the loss is at most $3K/(2u^2)$. An actual optimum has no larger loss. Nor can its orbit average have larger loss, by the rotation argument. Consequently the scalar loss at $\widehat a$ is at most $3K/(2u^2)$.

The interval $[a_*-3/u,a_*+3/u]$ lies inside $I$ by $\alpha\le a_*\le1$ and $u\ge512$. At each end of this smaller interval the scalar loss is at least $9d/(2u^2)$, by integrating the second derivative from the stationary point. This exceeds $3K/(2u^2)$ strictly. The scalar objective is strictly concave on the full allowed domain, so no point beyond these two ends can have smaller loss. This proves the first assertion, and multiplication by $8u$ gives the second.
\end{proof}

The estimate on the whole interval $I$ addresses a possible issue with rounding when $p$ is very near one. The true continuous maximizer has $a_*\le1$, but rounding could push the rail mean to the other side of one. Restricting the curvature test to the range of the continuous means would not justify the comparison at $\widehat a$.

\subsection{A uniform comparison on a sphere}

The next estimate compares an arbitrary unbalanced integer vector to a balanced choice with the same two orbit totals. It applies whether or not the original vector is already close in Euclidean norm to the continuous optimum.

\begin{lemma}[Third-order bound]\label{l:third}
Let $a\in I$, $v\in U$, $\norm v\le\sqrt5$, and $u\ge512$. Put $B_2=0$, $B_3=7$, $B_4=75$, $B_5=360$. Then
\begin{equation}\label{eq:taylor}
\left| F_j(w(a)+v/u)-F_j(w(a))
          +\frac{v^\top H_j(a)v}{2u^2}\right|
 \le B_j \frac{\norm v^3}{u^3}.
\end{equation}
\end{lemma}
\begin{proof}
The linear term vanishes by transitivity within each orbit. For degree two the expansion is exact. The segment in the higher degrees stays in $[0,6/5]^{12}$, since the largest possible coordinate of $w(a)$ is $3-2(46/50)=1.16$ and the perturbation is at most $\sqrt5/512$.

Every third derivative with a repeated index vanishes. For a specified triple of distinct indices, the remaining choices in a product are bounded by $\binom9{j-3}$. Taylor's factor $1/6$ compensates the six orders of each triple. The remainder, after multiplication by $u^3$, is bounded by
\[
 \binom9{j-3}(6/5)^{j-3}
       \sum_{i<k<l}|v_i v_k v_l|
 \ \le\
 \binom9{j-3}(6/5)^{j-3}
       \frac{12^{3/2}}6\norm v^3 .
\]
Here the first expansion of $(\sum|v_i|)^3$ includes every displayed term six times, and Cauchy--Schwarz bounds the sum of absolute values. The constants $7,75,360$ round the three upper bounds upwards.
\end{proof}

\begin{theorem}[Optimization with both totals prescribed]\label{t:fixed}
Suppose $u\ge512$ and $a\in I$ with $8ua$ and $4u(3-2a)$ integral. Among nonnegative integer vectors of these two totals, every vector failing separate balance is strictly dominated in \emph{each} of $F_2,F_3,F_4,F_5$ by one and the same separately balanced vector. The latter is given by Table~\ref{tab:round}.
\end{theorem}
\begin{proof}
Let $x=u w(a)+h$ fail separate balance, with $h\in U$. As above let the rail and rung residues be $r,l$ and put $\rho=\sqrt{L_{rl}+2}\le\sqrt5$. Then $\norm h\ge\rho$. Write $v=\rho h/\norm h$ and let $M$ be the mask for $r,l$.

On the set of vectors with prescribed totals the orbit average maximizes each $F_j$, by concavity of $F_j^{1/j}$ and symmetry. On a segment starting at this maximum the root is nonincreasing. Hence
\[
 F_j(w(a)+h/u)\le F_j(w(a)+v/u).
\]
The point on the right need not be integral. We only use the sphere to bound the value of the polynomial from above.

By Lemmas~\ref{l:round} and \ref{l:third}, subtracting this upper bound from the value at $w(a)+h_M/u$ gives a difference bounded below by
\begin{align*}
 \frac{(1-4/5)c_j\rho^2}{2u^2}
    -\frac{B_j(\rho^3+\norm{h_M}^3)}{u^3}
 &\ \ge\ \frac{\rho^2}{u^2}
 \left(\frac{c_j}{10}-\frac{2B_j\sqrt5}{u}\right).
\end{align*}
Every parenthesis is positive at $u=512$ and increases or stays constant thereafter. In the tightest case, degree five, $720\sqrt5/512<7/2$. Multiplying back by $u^j$ gives the claim. The vector $u w(a)+h_M$ has the prescribed totals by construction. Its lengths are positive since $a$ and $3-2a$ are bounded away from zero throughout $I$.
\end{proof}

Combining Theorem~\ref{t:fixed} and Proposition~\ref{p:mean} proves the explicit separate-balance assertion in Theorem~\ref{t:struct}. In particular for $m\ge6144$ every optimal rail differs from $u a_*$ by less than four, and every optimal rung differs from $u(3-2a_*)$ by less than seven. These estimates allow for all ties. The bound for the remaining finite sizes in Theorem~\ref{t:law} then follows even by the trivial length bound, independently of the compactness proof.

\section{Finding the optimum as the probability varies}\label{sec:algorithm}

\subsection{A bounded list for a single probability}

The two totals reduce the optimization for large $m$ to a short list. For each possible integer rung total $T$, let
\[
 m-T=8A+r,\quad 0\le r<8,\qquad
 T=4B+l,\quad 0\le l<4 .
\]
A separately balanced vector has $r$ rails of length $A+1$ and the others of length $A$. It has $l$ rungs of length $B+1$ and the others of length $B$. At a fixed total there are therefore at most
\[
 \binom84\binom42=420
\]
choices even before taking graph symmetries into account. For $m\ge6144$ it suffices to consider those $T$ in \eqref{eq:total}. The closed interval of radius 24 contains at most 49 integers. This gives the stated bound $20580$. The actual number for the open interval is at most 48.

For rational $p$ the list can be found with integer arithmetic. The test $T\le4u(3-2a_*)+24$ amounts to comparing $a_*$ with the rational number $(12u+24-T)/(8u)$. The derivative of the scalar polynomial is strictly decreasing on $[0,3/2]$ and vanishes at $a_*$. Thus a substitution and a sign test give the comparison, with endpoints outside the interval settled immediately. Use the other sign for $T\ge4u(3-2a_*)-24$. Binary search on $0,\ldots,m$ finds the two extreme integers in the closed interval. No algebraic number library is needed.

For each resulting vector compare
\[
 F_2(x)+zF_3(x)+z^2 F_4(x)+z^3 F_5(x)
\]
using $z=(1-p)/p$. This differs from reliability by subtracting the common first two terms and dividing by a positive factor. If $p=a/b$ in lowest terms, multiplying by $a^3$ clears the denominators. In each degree at most $\binom{12}5$ monomials occur. With the graph represented by the twelve lengths, the bit cost is polynomial in the bit lengths of $a,b,m$. Writing all edges of a long subdivision of course takes additional output time. The distinction matters when $m$ is given in binary.

For $12\le m<6144$ an exact fallback is to enumerate the positive compositions of $m$ into twelve lengths on $W$. This is a finite prescription with a large worst case. It does not prove separate balance at every smaller size. For the seven small cases the contractions of Table~\ref{tab:small} suffice.

\subsection{A linear number of changes}

For clarity, call a change a value of $p$ at which the polynomial giving the upper envelope on a left open interval differs from the one giving it on a right open interval. Several nonisomorphic graphs can have identical reliability polynomials. We count identical polynomials just once in the envelope, and account for distinct graphs separately.

\begin{proof}[Proof of Theorem~\ref{t:switch}]
It remains to count the designs as the probability varies. Let
\[
 T_*(p)=4u(3-2a(u(1-p)/p)).
\]
This continuous function ranges over the open interval from $4u$ to $4u(3-2\alpha)$, of length $8u(1-\alpha)$. For a fixed $m$ there are finitely many distinct candidate polynomials. The set of probabilities where any two distinct ones tie is finite. Outside this set the highest polynomial stays highest on an open neighborhood. Choose one optimal graph for each distinct polynomial that wins on an open interval. For any such interval the same representative wins on the whole interval, so its rung total is within 24 of $T_*(p)$ throughout.

Consequently the closed intervals of radius 24 about the selected rung totals cover a dense subset of the range of $T_*$. Their finite union is closed, so it covers the whole range. The number of distinct winning polynomials is at least
\[
 \frac{8u(1-\alpha)}{48}=\frac{(1-\alpha)m}{72}.
\]
This is a lower bound for distinct graph types as well. The upper bound for types is $420(m+1)$, by enumerating all rung totals and using separate balance. It includes any types optimal only at an isolated probability.

For the changes, the number of winning polynomials minus one is a lower bound, by reading them in order of $p$. To bound the number above, suppose two distinct polynomials tie for the maximum. Their representing lengths have rung totals differing by less than 48 by \eqref{eq:total}. There are at most $420(m+1)$ labelled choices for the first vector and at most $97\cdot420$ for a second vector whose total is within 48 of the first. After removal of the common terms, a tie between different polynomials is a root of a nonzero polynomial of degree at most three in $z$. Since $z$ is strictly monotone in $p$, each pair contributes at most three candidate changes. This proves a linear upper bound even if isolated ties are included.
\end{proof}

The estimate uses the order of the totals only to reduce the number of pairs that can meet. No monotonicity of the actual discrete optimizing total is assumed. The continuous total is monotone, and it is the distance from this continuous total that controls how often a comparison can matter.

\subsection{A finite description of the whole envelope}

The preceding proof gives a way to determine every regime at a fixed large size without sampling the probability. Form all positive separately balanced vectors and keep one representative of each polynomial, retaining the list of graphs it represents. For pairs whose totals differ by at most 48, form the difference after dividing out the common positive factors. Find its positive real roots. A root of multiplicity two can contribute a point of contact and should be kept even if the sign does not change. Sort the roots and compare all candidate polynomials at a point of each complementary interval and at its finite endpoints.

To justify discarding pairs with larger total difference when using one representative per polynomial, observe that the entire list representing a winning polynomial is optimal wherever that polynomial wins. Every chosen representative therefore satisfies \eqref{eq:total} at a tie for the maximum. On any complementary interval a change in the winning polynomial would give a tie by continuity, one of the retained roots. Thus one test in each interval suffices. It is harmless for many retained roots to lie below the envelope.

An entirely rational procedure can isolate the roots. First divide a polynomial by its greatest common divisor with its derivative, retaining a square-free polynomial. For a cubic with leading coefficient $a_d$ all roots lie in the closed disc of radius $1+\max_{i<d}|a_i/a_d|$, by comparing the leading term with the geometric sum of the others. Subdivide at the real critical points, which solve equations of degree at most two. The square-free polynomial does not vanish there, so its signs are determined by sufficiently accurate rational bounds on those points. On each resulting monotonic interval compare endpoint signs and bisect if needed. Common roots of distinct polynomials can first be identified by a greatest common divisor. At an isolated root, a comparison polynomial either vanishes there by this test or has fixed sign in a sufficiently small rational neighborhood. This gives exact comparisons also at the endpoints. This gives a finite method. Comparing every pair at every root need not take linear time.

\section{The integer transitions near perfect survival}\label{sec:windows}

The limits in Corollary~\ref{c:change} identify the first scale at which the lengths become uneven. They do not distinguish probabilities approaching a threshold from the same side. We now resolve two further scales. The first correction is universal in an appropriate variable. The second depends sharply on the residue. Even the number of units transferred at the first change depends on the residue.

Write $\varepsilon=u^{-1/2}$ and use
\[
 c=u\lambda^2,\qquad z=\frac{1-p}{p}=\sqrt{c}\,u^{-3/2}.
\]
We measure distance from perfect survival by increasing $c$. The graph with lengths $x^*$ is the unique optimum for all sufficiently small positive $c$ at fixed $m\ge12$. Let $b_m$ be the infimum of $c>0$ at which an optimum fails overall balance, with the infimum of the empty set taken to be infinity. We will see that $b_m$ is a genuine crossing for all sufficiently large $m$.

\begin{theorem}[Location of the first unbalanced optimum]\label{t:fine}
Along any fixed residue $s$ let $r=c_s$ as in Corollary~\ref{c:change}. Then
\begin{equation}\label{eq:fine}
 b_m=r+r^{3/2}\varepsilon+\zeta_s\varepsilon^2+O(\varepsilon^3),
\end{equation}
where
\[
\begin{array}{c|rrrrrrrrrrrr}
s&0&1&2&3&4&5&6&7&8&9&10&11\\\hline
4\zeta_s&84&81&86&85&340&87&86&85&80&85&80&77 .
\end{array}
\]
At the first tie every unbalanced optimum has a larger rung total than $x^*$ by exactly two if $s\in\{0,1,2,4,6,8,9\}$ and by exactly one otherwise.
\end{theorem}

For example, in residue zero a single transfer from a rail to a rung minimizes the leading quadratic loss at the transition, but cannot win the first tie. It creates unequal incident sums. Two transfers can preserve equality of all eight such sums. The fourth deletion count then distinguishes two transfers from four.

\subsection{The pieces of the objective}

Write $d=x-q\one$, $h=d-(s/12)\one$ and
\[
 R(d)=\sum_{i=8}^{11}d_i,\qquad L(d)=R(d)-s/3.
\]
Thus $R$ counts deviations in the last four positions from the integer $q$, whereas $L$ uses the real mean $u$. For every bounded interval of $c$ all optimal offsets $d$ belong to a fixed finite set once $m$ is large. This follows from Theorem~\ref{t:law} and $1-a(\lambda)=O(\lambda^2)$. Conversely any fixed finite set of integral offsets with sum $s$ gives positive lengths for all sufficiently large $m$.

Subtract the value at $\one$ on the real simplex, and multiply by $u^2$ after normalizing the coefficient of $F_2$ to one. More precisely, define
\[
 J_c(d)=u^2\sum_{j=2}^5\lambda^{j-2}
 \big(F_j(\one+h/u)-F_j(\one)\big).
\]
Ranking the offsets by $J_c$ is exact for $c>0$. Let $G=\nabla^2 F_4(\one)$, so $G=-H_4(1)$. Its diagonal entries vanish and its off-diagonal entry $G_{ij}$ counts deletable four-sets containing $i,j$. We will use
\begin{align}
 J_c(d)&=A_c(d)+\varepsilon D_c(d)+\varepsilon^2 K_c(d)
   +O(\varepsilon^3),\label{eq:pieces}\\
 A_c(d)&=-\tfrac12\norm h^2+cL(d),\nonumber\\
 D_c(d)&=-\sqrt c\,\big(4\norm h^2+\tfrac12\norm{Bh}^2\big)
                 +7c^{3/2}L(d),\nonumber\\
 K_c(d)&=\tfrac c2 h^\top G h .\nonumber
\end{align}
Here $B$ is the unsigned incidence matrix of $W$. The bounds are uniform on the bounded sets specified above. On compact subintervals of $c>0$ the expansion may also be differentiated in $c$, with the same error order.

To verify the expansion use \eqref{eq:second} and \eqref{eq:cubic} at mean one. The cubic remainder of $F_3$ contributes a multiple of $\lambda/u=\sqrt c\,\varepsilon^3$. At $\one$, each gradient is constant on the two edge orbits. Its rung entry minus its rail entry is $-f_j'(1)/8$. The differences are $1,7$ for $j=4,5$. The linear terms after scaling are therefore $cL$ and $7\varepsilon c^{3/2} L$. The quadratic term of $F_5$ starts at order $\varepsilon^3$, and terms of degree at least three from $F_4$ start at order $\varepsilon^4$. These are polynomial expansions in $\varepsilon$ and $\sqrt c$, which justifies both uniformity assertions.

\subsection{Every fixed positive integer threshold}

For a fixed positive integer $r$, put
\[
 s-4r=12l+t,\qquad 0\le t<12 .
\]
The integer $l$ can be negative. Denote by $I$ the indicator vector of the four rungs. The following tie description works also at thresholds after overall balance has been lost.

\begin{proposition}\label{p:jumps}
If $c\to r$, every optimal offset eventually has the form
\begin{equation}\label{eq:tie}
 d=l\one+r I+M,\qquad M\in\{0,1\}^{12},\quad |M|=t .
\end{equation}
Put $k=|M\cap I|$, interpreting indicators as sets. If $(c-r)/\varepsilon$ tends to a limit $\theta$ in the extended real line, then eventually
\[
\begin{array}{c|c}
 \theta< r^{3/2}& k=\max(0,t-8)\\
 \theta> r^{3/2}& k=\min(4,t).
\end{array}
\]
In either case $BM$ is balanced. If $\theta=r^{3/2}$ the balance of $BM$ still holds.
\end{proposition}

\begin{proof}
At $c=r$ complete the square in $A_r$. Apart from an additive constant it is $-\norm{d-rI}^2/2$, since the sum of $d$ is fixed. The maximizing integer vectors are exactly \eqref{eq:tie}. The boundedness of the optimal offsets and the positive gap to all other vectors in the finite list give the first claim.

For two vectors in \eqref{eq:tie} use $\Delta$ for the difference of their values, in a fixed order. Then
\[
 \Delta L=\Delta k,\qquad
 \Delta\norm h^2=2r\Delta k,\qquad
 \Delta\norm{Bh}^2=\Delta\norm{BM}^2 .
\]
The last equality uses $BI=\one$ on the vertices and the fact that $\sum_v(BM)_v=2t$. Substitution gives
\begin{equation}\label{eq:window}
\begin{aligned}
 \Delta J_c&=(c-r-r^{3/2}\varepsilon)\Delta k
 -\tfrac12\varepsilon\sqrt r\,\Delta\norm{BM}^2\\
 &\hspace{2em}+O(\varepsilon|c-r|+\varepsilon^2).
\end{aligned}
\end{equation}
Both extreme $k$ values permit a balanced $BM$. At the upper extreme take $M=B_t$ in the notation of Table~\ref{tab:masks}. At the lower extreme use the complement of $B_{12-t}$ if $t>0$, and the empty mask if $t=0$. A complement changes each incident sum $w$ to $3-w$ and hence preserves balance. Thus the absolute minimum of the squared norm is achieved at both extremes.

For finite $\theta$, divide by $\varepsilon$ and use the two simultaneous minimizers just constructed for the incident cost. A nonzero coefficient of $\Delta k$ selects its preferred extreme strictly. At equality the incident cost alone remains. For infinite $\theta$ first divide by $|c-r|$ to force the preferred extreme, then compare within that extreme by dividing by $\varepsilon$. The finite choice of masks converts all strict inequalities in the limits to eventual assertions.
\end{proof}

Between consecutive nonnegative integers $r$ and $r+1$, if $c$ tends to an interior point, the leading solution has form \eqref{eq:tie} with $k$ at the upper extreme for $r$. Indeed, after subtracting $rI$ the problem is to maximize
\[
 -\tfrac12\norm{d-rI}^2 +(c-r)\sum_{i\ge8}(d-rI)_i .
\]
A transfer between entries differing by at least two gains at least one in the first term and loses less than one in the second. Among balanced vectors of shifted entries the second term selects the largest $k$. This proves that the extremes on the two sides of a threshold agree with their respective open intervals. When $t=0$ the two extremes coincide and there is no change of total at that integer.

\subsection{Separating the tied totals}

To see what happens at the common displacement $r^{3/2}\varepsilon$, set
\[
 c=r+r^{3/2}\varepsilon+\xi\varepsilon^2.
\]
Restrict to \eqref{eq:tie} with $BM$ balanced. For bounded $\xi$ the comparison now reads
\begin{align}
 \varepsilon^{-2}\Delta J_c&=\xi\Delta k+\Delta P_r(M)+O(\varepsilon),\label{eq:window2}\\
 P_r(M)&=\tfrac{13}2r^2 k+\tfrac r2 h^\top G h.\nonumber
\end{align}
In fact $\Delta D_c=\sqrt c\,(-8r+7c)\Delta k$ on this list. Its derivative at $r$ is $(13/2)\sqrt r\,\Delta k$. Multiplication by $r^{3/2}$ accounts for the first summand in $P_r$. The second is the difference of the $K_r$ terms.

These comparisons explain why simply rounding the two continuous orbit means would lose information. Two masks with the same $k$ can have different incident sums. Even if those sums have the same multiset, $G$ can distinguish the arrangements. Equations \eqref{eq:window} and \eqref{eq:window2} test those effects in order.

\subsection{The first switch in each residue}

Take $r=c_s$. Then $t=s+8$ for $s\le3$, $t=8$ for $s=4$ and $t=s-4$ otherwise. In particular $t\ne0$. Put $k_0=\max(0,t-8)$ and $j=k-k_0$. Among masks in \eqref{eq:tie} the overall balanced vectors are exactly those with $j=0$. This follows by inserting $l=-1$ in the first two cases and $l=0$ in the third. All the others have rung total larger by $j$.

Of the masks with $BM$ balanced and $k=k_0+j$ let $p_j$ be the maximum of $P_r(M)$. The subscript $s$ is understood. Record
\[
 d_j=4(p_0-p_j).
\]
A missing value means that no mask survives for this $j$. The symbol $d_j$ here denotes a scalar difference, independent of any individual coordinate of an offset.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rr|rrrr|l@{}}
\toprule
$s$&$t$&$d_1$&$d_2$&$d_3$&$d_4$&Witness masks, starting at $j=0$\\
\midrule
0&8&--&168&--&352&\texttt{0ff 3ee f55}\\
1&9&83&162&249&--&\texttt{1ff 3ef 7de f5b}\\
2&10&88&172&--&--&\texttt{5ff 7df f6f}\\
3&11&85&--&--&--&\texttt{7ff f7f}\\
4&8&--&680&--&1392&\texttt{0ff 3ee f55}\\
5&1&87&--&--&--&\texttt{001 100}\\
6&2&88&172&--&--&\texttt{009 102 500}\\
7&3&85&178&267&--&\texttt{025 124 304 700}\\
8&4&--&160&--&336&\texttt{055 344 f00}\\
9&5&87&170&257&352&\texttt{05b 156 34a 748 f01}\\
10&6&80&168&252&344&\texttt{06f 16b 34e 749 f09}\\
11&7&77&162&251&336&\texttt{07f 16f 36d 74d f25}\\
\bottomrule
\end{tabular}
\caption{Fourth-order count comparisons at the first transition. The witnesses are masks $M$ in \eqref{eq:tie}. In each row skip missing columns when reading the list.}\label{tab:transitions}
\end{table}

Here are exact instructions to verify Table~\ref{tab:transitions}. For each $t$ choose all $t$-subsets of the edge list in Table~\ref{tab:graphs}, at most $924$ subsets per row. Retain if the range of the eight incident counts is at most one. Form the integral vector
\[
 v=12(l\one+rI+M)-s\one .
\]
For every retained mask compute
\[
 288P_r(M)=1872r^2 k+r\sum_{S\in\mathcal D_{W,4}}
 \left(\left(\sum_{i\in S}v_i\right)^2-\sum_{i\in S}v_i^2\right).
\]
The displayed formula expands the Hessian without forming its matrix. For each $j$ keep the largest integer and the least numerical mask attaining it. Subtract this integer from the one for $j=0$ and divide the result by 72. This gives the table, including the stated witnesses, by a finite integer calculation. The omitted columns include cases where a total is feasible but the vertex test fails. For instance, a matching on all eight vertices with one rung and three rails is impossible. Removing the ends of a single rung leaves two odd rail paths, each of which would need a perfect matching.

\begin{proof}[Proof of Theorem~\ref{t:fine}]
Consider the comparison at $c=r+r^{3/2}\varepsilon+\xi\varepsilon^2$. Within the masks with balanced incident sums the leading advantage of the best in class $j$ over the best in class zero, divided by $\varepsilon^2$, is
\[
 j\xi-d_j/4+O(\varepsilon).
\]
Thus the first leading crossing occurs at
\[
 \min_{j>0}\frac{d_j}{4j},
\]
over the nonempty classes. Table~\ref{tab:transitions} gives precisely the constants $\zeta_s$, with a unique minimizing index in each row. In particular, at $\xi=\zeta_s\pm1$ the zero class wins strictly over every positive class on the minus side and loses strictly to at least one on the plus side, for all sufficiently large $m$. Proposition~\ref{p:jumps} excludes every other mask at these test points.

To justify that this brackets the first crossing, choose a fixed small interval $[r-\delta,r+\delta]$ with $\delta>0$. On this whole interval only masks of \eqref{eq:tie} can win if $\delta$ is sufficiently small and $u$ sufficiently large. Indeed take a common finite list of possible optimal vectors from the length law on $[r-1/2,r+1/2]$, adjoining all masks in \eqref{eq:tie}. At $r$ the leading gap to vectors outside \eqref{eq:tie} is strictly positive if any are present. Continuity gives the assertion on reducing $\delta$. For $0<c\le r-\delta$ overall balance follows uniformly for large $u$, since a countersequence has a convergent subsequence contradicting Corollary~\ref{c:change}.

Within the fixed interval, every difference between a positive class and the zero class has derivative $j+O(\varepsilon)$ in $c$ by \eqref{eq:pieces}. This is at least $1/2$ for large $u$. Consequently the maximum over positive classes minus the maximum over class zero increases strictly, with change at least half the increase in $c$. To see this, take the positive maximizer at the earlier point and the zero maximizer at the later point and compare this fixed pair. This proves that there is exactly one crossing in the interval. At it both maxima are attained. Since $\xi$ is now bounded, Proposition~\ref{p:jumps} again restricts to balanced incident sums. The error in the scaled comparisons is uniform, so at the crossing $|\xi-\zeta_s|=O(\varepsilon)$ and only the unique minimizing positive index can tie. This proves \eqref{eq:fine} and the assertion on the first total.
\end{proof}

\subsection{A worked transition}

In residue one the first three possible gains after a change of total, scaled by $4/\varepsilon^2$ relative to the best balanced offset, are
\[
 4\xi-83,\qquad 8\xi-162,\qquad 12\xi-249
\]
up to $O(\varepsilon)$. The first line cannot lead even though it has the smallest constant loss. To beat zero it needs $4\xi\ge83$, but at such a value the second line already beats it. The second line crosses zero at $4\xi=81$, and the third takes over at $4\xi=87$. Here $r=1$, $l=-1$ and $t=9$. The second line has a witness $M=\texttt{7de}$. Among the eight rails six have length $q$, two have length $q-1$, and among the four rungs three have length $q+1$ and one has length $q$. Compared with $x^*$ two units have moved to the rungs. The initial transfer of a single unit was skipped.

The same method gives all leading lines in the bounded $\xi$ window for any fixed $r$. Further ties between masks of one total require additional orders or direct comparison of the exact polynomials. No assertion about a universal finite value of $m$ at which the asymptotic lines give the exact sequence is needed here.

\section{Spanning trees and the cost of integer lengths}\label{sec:trees}

The limit of survival tending to zero at fixed size selects the spanning-tree count before any other comparison. At a growing size we can ask a finer question. How far below the best real tree polynomial must integer subdivisions lie? The answer has fluctuations of order $m^3$ about a leading term of order $m^5$. We identify every subsequential limit of the rescaled fluctuations. We start with a second way to compute the leading term and to see the local curvature.

\subsection{The complement of a tree in cycle coordinates}

For a connected graph $H$ orient each edge and choose a spanning tree $T_0$. Every edge outside $T_0$ determines one cycle in its union with $T_0$. Record this cycle as a row with entries $0,\pm1$, using $+1$ on the determining edge and signing all other traversals according to the orientation. Let $C$ be the matrix of these rows and let $d=|E(H)|-|V(H)|+1$. The unit-weight Gram matrix $CC^\top$ is a mesh matrix in the terminology of Cappell and Miller \cite{CMesh}. The identity below is the first Symanzik polynomial formulation of the matrix-tree theorem \cite[Definition 2.8 and Proposition 2.9]{ABBF}. We give a proof to specify which weights enter the determinant.

\begin{lemma}\label{l:cycle}
For indeterminates $x_e$,
\begin{equation}\label{eq:cycles}
 F_{H,d}(x)=\det\big(C\operatorname{diag}(x)C^\top\big).
\end{equation}
The same identity holds if the rows are replaced by any integral basis of the integer circulations on the oriented graph.
\end{lemma}
\begin{proof}
A circulation assigns signed values to the edges with zero net outflow at every vertex. An integral circulation is uniquely specified by its integral values off $T_0$. The rows of $C$ realize those values one at a time, and a circulation supported on the tree vanishes by removing leaves. Thus these rows form an integral basis. In particular a change of integral basis has determinant $\pm1$.

By Cauchy--Binet the coefficient on $\prod_{e\in S}x_e$ for a $d$-set $S$ is the square of the minor with columns $S$. If $H-S$ is a tree, use it for the initial tree to make this minor an identity matrix, up to ordering and signs. If $H-S$ is disconnected, it still has $|V(H)|-1$ edges. Therefore it has a cycle. Its circulation gives a nonzero row combination vanishing on all columns of $S$, and the minor is zero. These are precisely the two cases in the definition of $F_{H,d}$.
\end{proof}

The formula is useful in an optimization because its matrix is linear in the individual lengths. Write $c_i$ for column $i$ of $C$ and set
\[
 M(x)=\sum_i x_i c_i c_i^\top .
\]
At a positive point this matrix is positive definite. At a nonnegative point with positive determinant it is positive definite as well, since every summand is positive semidefinite.

\begin{proposition}\label{p:strict}
If $H$ is a loopless connected graph with at least two vertices and all cuts of size at least three, the function $\log F_{H,d}(x)$ is strictly concave on the nonnegative domain where $F_{H,d}(x)>0$. On a simplex of total $N>0$ there is a unique maximizer of $F_{H,d}$. A point of positive value maximizes if and only if
\begin{equation}\label{eq:sensitivity}
 c_i^\top M(x)^{-1}c_i\le d/N\qquad\text{for all }i.
\end{equation}
Equality holds on every positive coordinate of an optimum.
\end{proposition}

This is the finite design criterion for a determinant, as in Kiefer and Wolfowitz \cite{KWdesign}, specialized to the columns of a cycle basis. The strictness here concerns the lengths themselves. A strictly concave log determinant on matrices would not by itself give strictness in the original coordinates.

\begin{proof}
We first prove injectivity of the linear map $h\mapsto M(h)$. For any edge $i=ab$ the graph $H-i$ contains two edge-disjoint $a,b$ paths by the edge form of Menger's theorem. Indeed every cut separating $a$ from $b$ still contains at least two edges. For this two-path case one can also start with any directed $a,b$ path, orient its used edges only backwards and leave the others available in both directions. If $b$ is unreachable from $a$, the reachable set would have only edges of the first path directed out across its boundary in the original traversal, and no entering path edge. The net number of departures of the first path is one, giving a cut of size one. A second route is therefore available. Cancel opposite traversals with the first path and discard cycles to obtain the two edge-disjoint paths.

Closing the paths with $i$ gives two circulations whose supports meet only in $i$. Their product under the diagonal bilinear form with entries $h$ is $\pm h_i$. If $M(h)=0$, the product vanishes for every pair of circulations, since the rows of $C$ span them. Hence all $h_i=0$.

Fix $M=M(x)>0$ and put $D=M^{-1/2}M(h)M^{-1/2}$. If $\rho_j$ are the eigenvalues of $D$, then close to $t=0$,
\[
 \log\det M(x+th)=\log\det M+\sum_{j=1}^d\log(1+t\rho_j).
\]
The second derivative at zero is $-\sum_j\rho_j^2$, strictly negative for $h\ne0$. This proves strict concavity on the stated convex domain. A maximizer on the simplex exists by compactness and has positive value by testing equal lengths, proving uniqueness.

The first derivative in coordinate $i$ is $c_i^\top M^{-1}c_i$ by taking the trace of $D$. Their weighted sum with weights $x_i$ is $d$. At a maximum moving towards any vertex $Ne_i$ has nonpositive derivative, giving \eqref{eq:sensitivity}. The weighted sum then forces equality on the support. Conversely these inequalities make every feasible directional derivative nonpositive. Concavity of the logarithm on its positive domain gives the global bound, and points of zero determinant are already strictly worse.
\end{proof}

\subsection{A five-row determinant on the Wagner graph}

Orient the rails in cyclic order and the rungs from $i$ to $i+4$ for $0\le i\le3$. Use as first row the oriented rail cycle. For the next four rows follow four consecutive rails starting at $i$ and return by the rung. This is an integral basis. One can first eliminate the four rung entries of a circulation and then express what remains as an integral multiple of the rail cycle.

With weight $a>0$ on the rails and $b$ on the rungs, the leading entry of $M$ is $8a$, each other entry in the first row is $4a$, and the lower block has entries
\[
 a(4-|i-j|)+b\,\mathbf 1_{i=j}\qquad(0\le i,j\le3).
\]
The Schur complement of $8a$ is $(b+2a)\operatorname{Id}+aJ$ with
\[
 J=\begin{pmatrix}
 0&1&0&-1\\
 1&0&1&0\\
 0&1&0&1\\
 -1&0&1&0
 \end{pmatrix}.
\]
Since $J^2=2\operatorname{Id}$ and $\operatorname{tr}J=0$, its two eigenvalues $\pm\sqrt2$ each have multiplicity two. Hence the determinant of $M$ equals
\[
 8a\big((b+2a)^2-2a^2\big)^2 .
\]
For $b=3-2a$ this gives $8a(9-2a^2)^2$, in agreement with \eqref{eq:fj}. Its derivative is $8(9-2a^2)(9-10a^2)$. At the maximizing value $\alpha$ the determinant is
\begin{equation}\label{eq:V4}
 V_4=f_5(\alpha)=\frac{31104}{25\sqrt{10}}.
\end{equation}
Indeed Proposition~\ref{p:strict} and rotation invariance force the real optimum on $W$ to have constant lengths in the two orbits. Lemma~\ref{l:coeff} bounds the real maximum on the other kernels by $384$, below even $f_5(1)=392$. To apply its real bounds on $\Delta$ simply scale a vector by six and divide back by $6^5$.

At the unit point the two sensitivities are $161/392$ and $168/392$, below and above $5/12$ respectively. At $w(\alpha)$ they both equal $5/12$. This gives another interpretation of the shift towards the rungs. The continuous lengths equalize the logarithmic gains from an added unit of either type.

\subsection{Integer tree maximizers}

Let $\tau_m$ be the maximum number of spanning trees on $m-4$ vertices and $m$ edges. The following statements hold in both classes, with the same maximum.

\begin{proposition}\label{p:trees}
For $m\ge72$ every tree maximizer is a positive subdivision of $W$. Uniformly for those maximizers
\[
 x=u w(\alpha)+O(1),\qquad
 \tau_m=u^5V_4+O(u^3).
\]
For $m\ge6144$ each orbit is balanced separately and the integer rung total differs from $4u(3-2\alpha)$ by less than $24$.
\end{proposition}

\begin{proof}
A multigraph with a bridge cannot maximize trees. Contracting the bridge preserves the tree count, and subdividing an edge on a cycle increases it. Every tree containing that edge admits one extension using both segments, and every tree avoiding it admits two, with at least one tree of the second kind. This remains valid for subdivision of a loop. Thus the reduction applies. Lemma~\ref{l:coeff} then shows that a tree maximizer must have a positive Wagner representative, since every alternative in its first three rows has strictly smaller fifth count than $x^*$. Such a subdivision is simple, yielding the assertion also in the simple class.

Now use the endpoint $\lambda=\infty$ of \eqref{eq:psi}. Rounding $u w(\alpha)$ with its sum fixed gives a loss $O(u^{-2})$ on the normalized simplex by stationarity. Scaling back by $u^5$ proves the count estimate. The quadratic bound of Proposition~\ref{p:uniform} shows that every maximizing vector lies within bounded distance of $u w(\alpha)$ in the unscaled coordinates. The proof of Proposition~\ref{p:mean} applies with weight one on $F_5$ and zero elsewhere. Together with Theorem~\ref{t:fixed} this proves the effective claims.
\end{proof}

This argument uses the fifth coefficient on its own. In general the limit of optima as $p$ goes to zero at fixed $m$ would select only some of the tree maximizers, since the fourth count and then the lower counts could break ties.

\subsection{The fluctuating term}

Put $H=H_5(\alpha)$ and define a vector of sum $s$ by
\[
 v_s(\theta)=(\underbrace{\theta,\ldots,\theta}_{8},
 \underbrace{s/4-2\theta,\ldots,s/4-2\theta}_{4}).
\]
On the integer hyperplane of sum $s$ consider the squared-distance function
\begin{equation}\label{eq:distance}
 g_s(\theta)=\frac12
 \min_{\substack{z\in\mathbb Z^{12}\\ \sum_i z_i=s}}
 (z-v_s(\theta))^\top H(z-v_s(\theta)).
\end{equation}
The form is evaluated only on the tangent space $\sum_i h_i=0$. It is positive definite there by the Hessian argument of Proposition~\ref{p:uniform}. All quantities in this minimization are explicit from the graph, independently of $m$.

\begin{theorem}\label{t:oscillation}
For $m=12q+s$,
\begin{equation}\label{eq:oscillation}
 \tau_m=u^5 V_4-u^3 g_s(u\alpha)+O(u^2).
\end{equation}
The function $g_s$ is continuous, periodic of period one and piecewise quadratic with finitely many pieces per period. Its range is a nondegenerate closed interval, equal to the set of subsequential limits of
\[
 \frac{u^5V_4-\tau_m}{u^3}
\]
along the residue $s$. The left endpoint is zero precisely when $4$ divides $s$.
\end{theorem}

\begin{proof}
The displacement $v_s(\theta+1)-v_s(\theta)$ is the zero-sum integral vector $w'(a)$. Translating the minimization variable gives periodicity. On $0\le\theta\le1$ the vectors $v_s(\theta)$ form a compact segment. A fixed integer test vector bounds the minimum from above. Positive definiteness on the tangent space bounds the distances of all minimizers, so only finitely many $z$ are needed throughout this segment. The minimum is continuous. Each polynomial being minimized has the same strictly positive quadratic coefficient, namely $w'(a)^\top H w'(a)/2$. Distinct such polynomials cross at most once. Hence the minimum is piecewise quadratic with a finite partition, and it cannot be constant. A zero requires $v_s(\theta)$ itself to be integral. This is possible precisely when $\theta$ is integral and $s/4$ is integral.

To identify the lattice shift, subtract the integer vector consisting of eight zeros and four entries $3q$ from $u w(\alpha)$. The resulting vector is $v_s(u\alpha)$. Subtracting the same vector from any integral length vector of sum $m$ therefore gives an admissible $z$ in \eqref{eq:distance}, and all such $z$ correspond to integral lengths if the nonnegativity condition is temporarily dropped. Every minimizing $z$ differs from $v_s(u\alpha)$ by a bounded vector by periodicity and the preceding compactness argument. Restoring the subtracted vector therefore gives strictly positive lengths for large $u$.

For each bounded zero-sum $h$, Taylor expansion at the stationary point gives
\[
 F_5(u w(\alpha)+h)=
 u^5 V_4-\tfrac12 u^3 h^\top H h+O(u^2).
\]
Use this first for a minimizing lattice displacement from \eqref{eq:distance} and then for an actual tree maximizer, whose displacement is bounded by Proposition~\ref{p:trees}. The first gives a lower bound for $\tau_m$ and the second gives the matching upper bound. The error constants can be chosen uniformly because the displacements in both applications stay in fixed bounded sets. This proves \eqref{eq:oscillation}.

Finally $\alpha$ is irrational. As $q$ increases, the points $(q+s/12)\alpha$ modulo one are dense, even after discarding any finite starting segment. To see this, by the pigeonhole principle some positive multiple of $\alpha$ lies within any prescribed distance $\eta>0$ of an integer without being equal to it. Iterating this step from any starting point, in its induced direction around the circle, gives gaps at most $\eta$ after one circuit. Thus each point on a period is approached along a subsequence. Continuity and compactness now give precisely the range asserted.
\end{proof}

For instance, at residue zero and $\theta=0$ all displacement costs can be avoided by taking $z=0$. At $\theta=1/2$ the first eight entries of $v_s$ are half-integral and contribute at least two to the squared Euclidean distance. On the tangent space the form $H$ dominates $35$ times the Euclidean form. On $U$ this is Lemma~\ref{l:round}, while on the orthogonal remaining direction it follows from $-f_5''(\alpha)/24>35$. Thus $g_0(1/2)\ge35$. This difference persists in the limit after scaling the tree deficit by $u^3$. A constant second coefficient in place of $g_0$ would give an incorrect approximation at this order.

The functions are also unchanged on replacing $s$ by $s+4$ within the residue list. This adds the integral vector $I$ to $v_s$ and increases the required sum by four, so the two minimizations correspond bijectively. The twelve residues of the uniform classification reduce to four functions for the first fluctuating term of the tree count.

\section{How much does the balanced design lose?}\label{sec:ratio}

The absence of a uniform optimum concerns an exact comparison. Its size can be measured without locating any crossing. Let $R_m^\star(p)$ be the maximum reliability, and $R_m^{\rm bal}(p)$ the value at the near-one design $x^*$ of Table~\ref{tab:masks}, with $m\ge12$. We compare these values at the same $m,p$, so the common factor $p^m$ cancels even when both values tend to zero.

Set
\[
 D(\lambda,a)=1+12\lambda+\sum_{j=2}^5\lambda^j f_j(a),
 \qquad \eta(\lambda)=\frac{D(\lambda,1)}{D(\lambda,a(\lambda))}.
\]
Extend $\eta$ to $0,\infty$ by limits. The continuity and endpoint behavior of $a(\lambda)$ show that $\eta(0)=1$ and $\eta(\infty)=392/V_4$.

\begin{theorem}\label{t:ratio}
Uniformly for all $0<p<1$, with $\lambda=u(1-p)/p$,
\begin{align}
 \frac{R_m^\star(p)}{p^m D(\lambda,a(\lambda))}
   &=1+O(u^{-2}),\label{eq:relmax}\\
 \frac{R_m^{\rm bal}(p)}{R_m^\star(p)}
   &=\eta(\lambda)+O(u^{-1}).\label{eq:relbal}
\end{align}
In particular
\[
 \lim_{m\to\infty}\ \inf_{0<p<1}
 \frac{R_m^{\rm bal}(p)}{R_m^\star(p)}
 =\frac{392}{V_4}=\frac{1225\sqrt{10}}{3888}.
\]
Along any sequence with $m\to\infty$ the ratio tends to this worst limiting value if and only if $\lambda\to\infty$.
\end{theorem}

\begin{proof}
On the normalized Wagner simplex the maximum among real length vectors is $D(\lambda,a(\lambda))$ after restoring the first two terms. Every integer maximizer is a Wagner subdivision. Rounding the continuous maximizer with its sum fixed gives a normalized loss $O(u^{-2})$ for $\Psi_\lambda$ uniformly. The corresponding bound for $D$ has the additional factor
\[
 \lambda^2(1+\lambda+\lambda^2+\lambda^3).
\]
Every $f_j(a)$ is positive and bounded away from zero on $[\alpha,1]$, so division by $D(\lambda,a(\lambda))$ absorbs this factor. This proves \eqref{eq:relmax} by comparison with the rounded competitor.

The vector $x^*/u$ is within $O(u^{-1})$ of $\one$. Bounded first derivatives on the simplex give the analogous relative estimate with $D(\lambda,1)$ for the balanced design, now with error $O(u^{-1})$ since $\one$ need not be stationary. Dividing the two estimates proves \eqref{eq:relbal}, using $\eta\le1$.

It remains to show that no finite parameter has an equally poor ratio. Put $A=V_4/392>1$. The individual coefficient ratios $f_j(a)/f_j(1)$ are at most one for $j=2,3$ and at most $A$ for $j=5$. For the fourth coefficient, $f_4'(1)=-8$ and $f_4''(a)\le-576$ on $[\alpha,1]$. Therefore
\[
 f_4(a)-409\le 8(1-a)-288(1-a)^2\le\frac1{18}.
\]
Thus $f_4(a)/409\le 1+1/(18\cdot409)<A$ by \eqref{eq:V4}. Comparing the two sums term by term gives $D(\lambda,a(\lambda))<A D(\lambda,1)$ for every finite $\lambda\ge0$, strictly already in the constant term. The unique minimum of the continuous function $\eta$ on the compactified interval is consequently at infinity. Uniformity of \eqref{eq:relbal} gives the claimed infimum since each $m$ admits every positive $\lambda$. Compactness also proves the last equivalence.
\end{proof}

The limiting ratio is about $0.996345$. Thus an unbounded number of changes of optimal design is consistent with a small relative loss for one fixed design at the same size. The bound concerns relative reliability. It neither compares the expected numbers of components nor controls performance after specifying which edges are especially vulnerable.

The finite and asymptotic results leave two natural problems. One is to determine whether separate balance has any exceptions below the effective threshold. The affirmative cases in Theorem~\ref{t:last} with $m\ge12$ already have separate balance, so the unresolved sizes in this range are confined to negative cases of the classification. Another is to compute the leading constant, if it exists, for the number of changes of the upper envelope. Even a description of all ties among masks at fixed totals would still require comparisons between neighboring totals. The limits in Section~\ref{sec:windows} treat such comparisons near perfect survival at each fixed integer threshold, without asserting a uniform asymptotic formula when the threshold itself grows with the size.

\appendix
\section{Reproducible arithmetic}\label{app:arithmetic}

The calculations for Sections~\ref{sec:kernels} and \ref{sec:cut}
reduce to integer inequalities. We give the supporting vectors,
the polynomial comparisons and the ranges of the finite sums.
All strict comparisons below are made after clearing positive
denominators.

\subsection{Supporting planes}

For each $j$ list the $j$-subsets of the twelve positions in Table~\ref{tab:graphs}. Retain a subset if the edges in the remaining positions connect all eight labels. For a listed vector $v$ compute $P$ as the sum of the products on the retained subsets and $g_i$ as the same sum restricted to subsets containing $i$, omitting $v_i$ from each product.

For $\sum x_i=M$ use $D=M\max_i g_i$ without a coordinate constraint. For $x_i\le s$ let $b=\max_{k\ne i}g_k$ and use $D=(M-s)b+s g_i$ after checking $g_i\ge b$. For $x_i\ge s$ the same formula uses $g_i\le b$. At $x_i=0$ use $D=Mb$ without a sign check. In each case $g\cdot x\le D$. The strict test against a bound $T$ in the tables is
\begin{equation}\label{eq:test}
 2D^j<(2T)j^jP^{j-1}.
\end{equation}
Thus the support vectors need only be positive. Scaling a vector has no effect. For example the $H_0$ row in degree five gives $P=34992$ and $\max_i g_i=5832$. For $M=12$ the resulting bound is $358.31808$.

\begin{table}[ht]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\scriptsize\begin{tabular}{@{}cccrl@{}}
\toprule
$H$&$j$&Constraint&$T$& $v$ in edge order\\
\midrule
$H_0$&3&none&$423/2$&1041 1054 951 1054 951 841 1060 951 951 1054 1054 1041\\
&4&none&408&1102 1124 888 1124 888 622 1128 888 888 1124 1124 1102\\
&5&none&384&3 3 2 3 2 1 3 2 2 3 3 3\\
$H_1$&3&none&$423/2$&1030 1030 925 1030 925 925 1022 1022 1022 1022 1022 1022\\
&4&none&408&1093 1093 815 1093 815 815 1046 1046 1046 1046 1046 1046\\
&5&none&384&9 9 5 9 5 5 8 8 8 8 8 8\\
$W$&4&$x_0=0$&408&1 6 5 5 5 5 5 6 6 6 5 5\\
&4&$x_8=0$&408&12 10 10 12 12 10 10 12 1 10 11 10\\
&5&$x_0=0$&384&1 24 21 17 21 17 21 24 27 27 21 21\\
&5&$x_8=0$&384&25 18 18 25 25 18 18 25 1 23 23 23\\
\bottomrule
\end{tabular}
\caption{Supporting planes at sum $M=12$ for Lemma~\ref{l:coeff}.}\label{tab:planes}
\end{table}

\begin{table}[ht]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\scriptsize\begin{tabular}{@{}ccl@{}}
\toprule
$j$&Constraint&$v$ in edge order\\
\midrule
4&$x_0\le11$&2200 2485 2449 2437 2449 2437 2449 2485 2574 2574 2530 2530\\
4&$x_0\ge13$&65000 60130 60718 60919 60728 60919 60718 60130 62327 62327 63042 63042\\
4&$x_8\le11$&626 611 611 626 626 611 611 626 550 634 635 634\\
4&$x_8\ge14$&1191 1215 1215 1191 1191 1215 1215 1191 1400 1258 1256 1258\\
5&$x_0\le10$&1000 1209 1186 1157 1187 1157 1186 1209 1398 1398 1356 1356\\
5&$x_0\ge14$&700 560 574 592 574 592 574 560 656 656 681 681\\
5&$x_8\le12$&2415 2333 2333 2415 2415 2333 2333 2415 2400 2736 2736 2736\\
5&$x_8\ge15$&5695 5859 5859 5695 5695 5859 5859 5695 7500 6761 6761 6761\\
\bottomrule
\end{tabular}
\caption{The eight strict cuts for $W$ at $M=148$, with $T=T_j$ from \eqref{eq:target}.}\label{tab:end}
\end{table}

\subsection{Polynomial comparisons}

For a fixed vector $v$ and each retained subset $S$ start at $1$, multiply successively by $(v_i+t)$ for $i\in S$, and add the resulting coefficient lists. This computes $F_j(v+t\one)$. In particular it suffices for \eqref{eq:36} and all twelve comparisons in Table~\ref{tab:witness}.

For the mask tests one may use the following faster equivalent formula. Put $a(A)=\#\{S\in\mathcal D_{H,j}:S\supseteq A\}$. Expansion gives
\[
 F_j(q\one+B)=\sum_{A\subseteq B,\ |A|\le j}a(A)q^{j-|A|}.
\]
Start with the indicator of the retained subsets. For each bit $i$ add the value at $A\cup\{i\}$ to that at $A$ whenever $i\notin A$. This yields $a(A)$, as each processed bit can now be included or omitted in a superset. Attach the corresponding power of $q$ to each nonzero count. Reverse the direction of the additions to sum these polynomials over subsets of $B$. Substitute $q=q_0+t$ by the binomial theorem.

Call a polynomial positive for this test when its constant
coefficient is strictly positive and all higher coefficients are
nonnegative. This is sufficient for strict positivity on $t\ge0$.
For each mask $B$ between $0$ and $4094$ let $s$ be its number
of set bits and identify $B$ with its indicator vector.

First compare the two Wagner vectors $(6+t)\one+B_s$ and
$(6+t)\one+B$, in degrees $3,4,5$ in that order. If $B$ is
an image of $B_s$ under $i\mapsto\pm i+b$ on vertices modulo
eight, the three differences vanish. Otherwise the first
nonzero difference passes the positivity test. The action on
edge indices here is induced by the action on unordered pairs
of vertices.

For the second comparison, for each of the four kernels $H$
form the polynomial
\[
 F_{W,5}(y_s+t\one)-F_{H,5}((q_s+t)\one+B).
\]
All $4\cdot4095$ polynomials pass the positivity test.
The missing all-ones mask is the zero mask at the next quotient.
The matrix tests in Lemma~\ref{l:round} use ordinary integer determinants. Fraction-free elimination suffices if one checks exact divisibility and positivity at each pivot.

\section{Generating and checking the coordinate bounds}\label{app:boxes}

The comparison in Lemma~\ref{l:finite} uses many supporting vectors. Here we specify a reproducible generator by elementary integer operations. Different choices of vectors may lead to larger boxes. Every discarded length is covered by the strict test \eqref{eq:test}. The correctness of that test is independent of how the vector was obtained.

\subsection{The vector generator}

Fix a kernel and degree $j$. The input is either the full simplex or a distinguished position $i$ and a level $s$ at sum $M$. In the first case put $M=12$, $s=0$ and let the free set $J$ be all twelve indices. In the second case $J$ is all indices except $i$. Set $D=10^6$ and $b=|J|$. Initialize each free coordinate at
\[
 \max\left(1,\left\lfloor\frac{12D(M-s)}{bM}\right\rfloor\right).
\]
The distinguished coordinate, if present, remains fixed at
$\max(1,\lfloor12Ds/M\rfloor)$. Thus even a cut at zero uses a strictly positive tangent vector. No point on a singular face is differentiated.

For at most 50 rounds compute $g=\nabla F_j(v)$, $Z=\sum_{k\in J}g_k$, and propose the simultaneous update
\begin{equation}\label{eq:step}
 v'_k=\max\left(1,v_k+\left\lfloor\frac{D(bg_k-Z)}{Z}\right\rfloor\right)
 \qquad(k\in J).
\end{equation}
Keep the fixed coordinate unchanged. The denominator is positive since every coordinate is positive, each retained product has at least two different factors, and at most one position is fixed. If $\max_{k\in J}|v'_k-v_k|\le2$, stop with the \emph{old} vector. Otherwise accept the update and continue. Finish by recomputing the gradient and the value at the returned vector.

The purpose of the update is to bring free gradient entries together, as at a stationary point subject to a fixed total. A common gradient would make the supporting plane constant on the free simplex. The normalization in \eqref{eq:step} allows one scale for all degrees. Integer floors may perturb the sum and the last vector need not be stationary. Neither condition enters \eqref{eq:test}.

\subsection{The side tests}

Compute the unrestricted vector $v$ once per kernel and degree. At each size $m$ first try the whole-simplex test with $M=m$ and $T=T_j(m)$. If it fails, work in turn with each orbit representative $i$ and put
\[
 a_i=\left\lfloor m v_i/\sum_k v_k\right\rfloor .
\]
For a lower coordinate bound start at $s=a_i$ and decrease by one while $s\ge0$. At each step generate a fresh vector for distinguished index $i$, level $s$, sum $m$. Use the plane for $x_i\le s$, including the sign check on its gradient unless $s=0$. On first success set $l_i=s+1$; if none succeeds set $l_i=0$. For an upper bound start at $s=a_i+1$ and increase by one while $s<m$. Use the plane for $x_i\ge s$ and on first success set $h_i=s-1$, otherwise retain $h_i=m$.

All coordinates in an orbit receive the same endpoints. Inconsistent intervals or a total outside the sum of the intervals yield an empty box. All remaining vectors are tested by direct substitution. Reusing a vector for repeated identical input arguments merely saves time. The full comparison can be reproduced using only this appendix, the edge lists, the reference masks and equation \eqref{eq:Qs}.

\subsection{Why gradients at approximate points suffice}

For example, consider one fixed upper bound against all $x_i\le s$. Write $\beta=\max_{k\ne i}g_k$. The identity
\[
 g\cdot x=M\beta+(g_i-\beta)x_i
             -\sum_{k\ne i}(\beta-g_k)x_k
\]
shows the direction of the sign test. If $g_i\ge\beta$ the right side is bounded by $M\beta+(g_i-\beta)s$, even when the trial point lies on neither the level nor the original simplex. The opposite sign works for $x_i\ge s$. Ignoring the sign could exclude an optimum very close to the tested face.

Another check is homogeneity. If all trial coordinates are multiplied by a positive integer $a$, $P$ acquires a factor $a^j$, while $g$ and the corresponding linear bound acquire $a^{j-1}$. Thus \eqref{eq:test} is multiplied on both sides by $a^{j(j-1)}$. A fixed integer scaling is legitimate even when the natural continuous stationary coordinates are irrational.

\subsection{Cross-checks on the enumeration}

The kernel count and the enumeration of lengths test distinct
parts of the argument. In the first, the orbit counts must add
to $16800$ after the cut test. In the second, an integer vector
can be visited at several degrees, so the number of visits is a
sum over triples consisting of a kernel, a degree and an edge
count. For a box with integer bounds $L_i,U_i$ a direct check
on its contribution at edge count $m$ is
\[
  [z^m]\prod_{i=1}^{12}\left(\sum_{a=L_i}^{U_i} z^a\right).
\]
An empty interval makes the product zero. The coefficient counts
the choices of one length in each interval whose sum is $m$.
It can be found by multiplying one factor at a time and retaining
only powers at most $m$, independently of the order in which the
lengths were enumerated. For the tree comparison at $148$ edges
in Section~\ref{sec:cut} the box contains $12157$ such vectors.

Several independent checks are available. Testing connectivity after deletion can use either vertex-label mergers or a search from one vertex. The coefficient of a given power of $t$ in a shifted product can be computed directly by selecting that many factors to supply $t$, without any subset transforms. The leading principal minors in Lemma~\ref{l:round} can be checked by rational elimination instead of the fraction-free algorithm. The box enumeration can use direct products at its leaves at a higher arithmetic cost. These alternatives leave the mathematical inequalities unchanged.

\section*{Generative AI disclosure}
OpenAI's Codex, a generative AI system, contributed extensively to the mathematical arguments, literature search, drafting, exact computations and internal checks. The finite tests use integer arithmetic. They do not constitute formal verification of the full proof.

\end{document}